%% file: labels.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Primes in a fixed residue class with an arbitrary weight on the quotient},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cM}{\mathcal M}
\newcommand{\cE}{\mathcal E}
\newcommand{\cI}{\mathcal I}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cP}{\mathcal P}
\newcommand{\cB}{\mathcal B}

\newcommand{\cH}{\mathcal H}
\newcommand{\cS}{\mathcal S}

\newcommand{\cW}{\mathcal W}
\newcommand{\cN}{\mathcal N}
\newcommand{\cV}{\mathcal V}
\newcommand{\cJ}{\mathcal J}

\newcommand{\cK}{\mathcal K}
\newcommand{\cG}{\mathcal G}
\newcommand{\vp}{\varphi}
\newcommand{\vt}{\vartheta}

\newcommand{\topr}{P^+}
\newcommand{\lowp}{P^-}
\newcommand{\fM}{\mathfrak M}

\makeatletter
\renewcommand*\l@section{\vskip2.1pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\freq}{\mathfrak m}
\newcommand{\mx}{\mathsf M}

\newcommand{\cZ}{\mathcal Z}
\newcommand{\cR}{\mathcal R}
\newcommand{\cQ}{\mathcal Q}
\begin{document}
\begin{center}
{\LARGE\bfseries Primes in a fixed residue class\\[3pt]
with an arbitrary weight on the quotient\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $q\in(Q,2Q]$ and $m\in(Y,2Y]$, where
$Y=(\log Q)^s\le\exp((\log Q)^\theta)$, $s\ge2$ and
$0<\theta<1/2$ is fixed. We count primes $qm+b$ for fixed
$b\ne0$, giving $m$ any complex weight of modulus at most one,
the same for all $q$. We can replace the von Mangoldt function
by the normalized indicator of integers free of prime factors
up to $s$. After division by $Y$ the error is $O(s^{-1+\eps})$
in every fixed mean over $q$, also over prime $q$ alone.
If we sieve only up to $2\le z\le s^{1-\delta}$ with
$\delta>0$ fixed, the largest error over the common weights
is of order $1/z$ as $s$ tends to infinity. A quadratic
character detects an omitted prime. We give related
bounds for the Liouville and M\"obius functions.

For almost all $q$ coprime to $b$, and also for almost all
prime $q$, we obtain $\pi(y;q,b)\sim\pi(y)/\varphi(q)$
simultaneously for all $y\ge q\exp(\ell(\log\ell)^{1+\eta})$,
where $\ell=\log\log Q$ and $\eta>0$. This last assertion
uses a theorem of Hughes on products of selected prime factors.
For the arbitrary weights we extend his determinant argument.
A separate estimate for a martingale gives the short sieve
in the main term.
\end{abstract}
\tableofcontents
\clearpage
\input{results}
\input{two}
\input{inputs}
\input{losses}
\input{sieve}
\input{counts}
\input{transfer}
\input{short}
\input{model}
\input{sharp}
\input{typical}
\input{typeone}
\input{reduction}
\input{rational}
\input{positions}
\input{sectors}
\input{returns}
\input{roots}
\input{trace}
\input{passage}
\input{arcs}
\input{references}
\end{document}

%% file: results.tex
\section{What can be seen in the quotient?}\label{sec:results}
Fix an integer $b\ne0$. Given a prime $p\equiv b\bmod q$,
we may ask how often the quotient $m=(p-b)/q$ belongs to
a set of our choice. There is a distinction between choosing
the set and choosing an interval in which to use it.
We choose the set before seeing $q$. We can choose the interval
afterwards.

For example, take $b=1$ and ask for $m$ in a prescribed set
of even integers. For an odd $q$, parity doubles the candidate
density there. Modulo three, one of the classes of $m$ may
be excluded, and the class depends on $q$. How many local
conditions do we need to account for an arbitrary set of
quotients?

For $z\ge 1$ define the normalized sieve weight
\[
   \Lambda_z(n)=\prod_{p\le z}\left(\frac p{p-1}\ind_{p\nmid n}\right),
\]
where $p$ runs over primes. We use $\Lambda$ for the von Mangoldt function,
$\mu$ for the M\"obius function and $\lambda$ for the Liouville
function. Throughout, $n\sim N$ under a sum or as a restriction
means $N<n\le2N$. Logs are natural. Put
\begin{equation}\label{eq:size}
    L=\log Q,\qquad \ell=\log L,\qquad
    Y=L^s,\qquad 1\le s,\qquad Y\le\exp(L^\theta)
\end{equation}
with $0<\theta<1/2$ fixed and $Q$ sufficiently large. Write
$\mathbb D=\{z\in\C:|z|\le1\}$. For $\xi:\mathbb N\to\mathbb D$
put
\[
 E_q(I;\xi,g)=\sum_{m\in I}\xi(m)g(qm+b).
\]
Here and below intervals are real and half open on the left,
and sums in them are over positive integers. Let $\|\cdot\|_r$
be either of the following norms of a function $f$
\[
   \left(\frac1Q\sum_{q\sim Q}|f(q)|^r\right)^{1/r},
   \qquad
   \left(\frac LQ\sum_{\substack{q\sim Q\\q\ {\rm prime}}}
                              |f(q)|^r\right)^{1/r}.
\]

\begin{thm}\label{th:test}
Under \eqref{eq:size}, for fixed $r\ge1$ and $\eps>0$,
uniformly in $\xi$,
\begin{equation}\label{eq:test}
   \left\|\frac1Y\sup_{I\subseteq(Y,2Y]}
                    |E_q(I;\xi,g)|\right\|_r
       \ll_{b,\theta,r,\eps} s^{-1+\eps},
       \quad
       g=\Lambda-\Lambda_s,\ \mu,\ \lambda.
\end{equation}
For $g=\Lambda-\Lambda_z$ with $2\le z\le L^{C_1}$,
$C_1>0$ fixed, the bound is
$O_{b,\theta,r,\eps,C_1}(s^{-1+\eps}+1/z)$.
\end{thm}

Taking $r=1$ allows an arbitrary second weight $\gamma(q)$ of
modulus at most one. For example, for any two sets of integers
$\cA,\cB$ the difference
\begin{equation}\label{eq:boxes}
  \sum_{\substack{m\sim Y,\ q\sim Q\\ m\in\cA,\ q\in\cB}}
                    (\Lambda-\Lambda_s)(qm+b)
\end{equation}
is $O(QY s^{-1+\eps})$. The expected value computed with
$\Lambda_s$ depends only on the sizes of the two sets in
residue classes modulo $\prod_{p\le s}p=\exp(O(s))=Y^{O(1/\ell)}$.
The test can retain the exact values of all prime factors
of $m$. If the set could instead be chosen separately for
each $q$, we could choose just the $m$ for which $qm+b$ is
prime. With that choice the difference in \eqref{eq:boxes}
would be $\gg_b QY$ as $s\to\infty$ for $\cB$ the set of
all moduli. Indeed, the sum of $\Lambda_s(qm+b)$ on a
full period in $m$, divided by the period, is
$\prod_{p\le s,\,p\mid q}p/(p-1)\ge1$ for $(q,b)=1$.
Thus the unrestricted sum of $\Lambda$ is $\gg_b QY$
by \eqref{eq:test} for the constant weight. Higher prime
powers give $o(QY)$ by the count in the proof of
Lemma~\ref{lem:mom}. On primes $\Lambda_s$ is
$O(\log(2s)/L)$ times $\Lambda$.

The term $1/z$ has the correct order. We give both a lower
bound over all tests and a version with matching bounds on
a common set of quotients. For a set $\cS$ of integers
in $(Y,2Y]$ write
\[
  \mathcal D_r(z;\cS)=
    \sup_{\substack{\xi:\mathbb N\to\mathbb D\\
                    \operatorname{supp}(\xi)\subseteq\cS}}
     \left\|\frac1Y\sup_{I\subseteq(Y,2Y]}
                 |E_q(I;\xi,\Lambda-\Lambda_z)|\right\|_r .
\]
When we omit $\cS$ we allow all the integers in the interval.

\begin{thm}\label{th:lower}
Suppose \eqref{eq:size} holds and $s\to\infty$.
Fix $r\ge1$, $C_1>0$ and $\eps>0$.
There exists a set $\cS$ missing $O(Y s^{-1+\eps})$
integers of $(Y,2Y]$ for which, in both norms,
\[
   \frac1z\ll\mathcal D_r(z;\cS)\ll\frac1z
                        \qquad(2\le z\le L^{C_1}).
\]
The lower bound holds already with $I=(Y,2Y]$.
In particular for each fixed $0<\delta<1$,
$\mathcal D_r(z)\asymp 1/z$ uniformly for
$2\le z\le s^{1-\delta}$.
\end{thm}

For a prime $p>z$ not dividing $2b$, take the quadratic
character $\chi$ modulo $p$. At the forbidden pairs
$qm=-b\bmod p$ the product $\chi(m)\chi(-bq)$ is always
one. Its average on all residue pairs is zero, as is its
average on the units. We will
restrict this test to quotients for which the analytic
estimate has an arbitrarily large logarithmic saving.
This proves the lower bound even for $z$ close to $s$,
where the upper error in \eqref{eq:test} could otherwise
mask the effect. At $z=s$ we still have a gap between
$1/s$ and $s^{-1+\eps}$ on all quotients. In particular $z=s^{1-\delta}$ for a fixed
$0<\delta<1$ cannot give \eqref{eq:test} for every $\eps>0$.

\subsect{Simultaneous estimates}
Let
\begin{equation}\label{eq:v}
                   \log\ell\le V\le\ell .
\end{equation}
In the next two theorems the exceptions for a given $A>0$
are at most
\begin{equation}\label{eq:exceptions}
    O(Q\exp(-AV))\ \text{integers }q\sim Q,\quad
    \text{including at most } O((Q/L)\exp(-AV))\ \text{primes}.
\end{equation}
Implied constants may depend on $b$ and all fixed parameters.
A dyadic $Y$ means a power of two.

\begin{thm}\label{th:uniform}
Fix $A,D,\eps>0$ and choose a function $\xi_Y:\mathbb N\to\mathbb D$
for each dyadic $Y$. With the exceptions \eqref{eq:exceptions},
for all such $Y$ in \eqref{eq:size} with $s\ge V$ and all
$I\subseteq(Y,2Y]$ of length $|I|\ge Y\exp(-DV)$,
\[
   \frac1{|I|}|E_q(I;\xi_Y,g)|\ll V s^{-1+\eps},
         \qquad g=\Lambda-\Lambda_s,\ \mu,\ \lambda .
\]
The exceptional set may depend on the chosen family of functions.
\end{thm}

For the unweighted count let $\pi(J;q,b)$ count primes
in $J$ congruent to $b$ modulo $q$, and $\pi(J)$ all primes
in $J$. We use $y$ as argument for $(0,y]$.

\begin{thm}\label{th:primes}
Fix $A,D,\eta>0$. With the exceptions \eqref{eq:exceptions},
for every $q\sim Q$ coprime to $b$ one has
\begin{equation}\label{eq:pnt}
 \pi(J;q,b)=\frac{\pi(J)}{\vp(q)}\big(1+O(V^{-\eta/2})\big)
\end{equation}
simultaneously for all
\[
  y\ge q\exp\big(\ell V^{1+\eta}\big),\qquad
  J=(0,y]\quad\text{or}\quad J=(y,y+\Delta],
                     \quad y\exp(-DV)\le\Delta\le y .
\]
\end{thm}

In particular one can take $V=\log\ell$. The lower limit for
$y/q$ is then $(\log Q)^{(\log\ell)^{1+\eta}}$, the intervals
may have relative length $\ell^{-D}$, and the exceptional
proportion in each family is $O(\ell^{-A})$. One needs
the second bound in \eqref{eq:exceptions} to draw this
conclusion for prime moduli. Neither this result nor
\eqref{eq:test} allows us to maximize over the class $b$.
Also the error one gets on adding up the dyadic estimates
is too large for the Elliott--Halberstam conjecture \cite{EH}.
\subsect{Earlier work}
Karalis and Cleveland \cite[Theorems 1.1 and 2.5]{KC}
used a weight on the cofactor of a product of selected
primes to study a fixed class up to moduli $x^{1-\delta}$
for fixed $\delta>0$. Bansemer and Breyer
\cite[Theorem 1.12]{BB}, \cite[Theorem 2.1]{BBmore} deduced
simultaneous results from a bilinear hypothesis. For a
fixed $0<\alpha\le1/2$ they start at
$y=q\exp((\log q)^\alpha)$ and obtain a relative error
$O((\log q)^{-\alpha+\eps})$. We use their idea of sieving
several linear forms in the modulus for exceptional
quotients. Hughes \cite[Theorem 36 and Corollary 37]{Hughes}
obtains many primes up to $q(\log q)^C$ for almost every
modulus in a fixed class. His estimate for selected products
is the analytic input for our proof of Theorem~\ref{th:primes}.
These estimates are from recent preprints.

For the constant test, \cite[Theorem 1.2]{QL} already gives
convergence in fixed moments, including for prime moduli,
as soon as $\log(x/Q)/\log\log x$ tends to infinity.
Theorem~1.3 there gives \eqref{eq:pnt} at $V=\ell$,
including the short intervals. The extra factor $1/L$ for
the primes at that endpoint follows by increasing $A$.
The new range in Theorem~\ref{th:primes} comes from keeping
track of the order of the moment and the length of the
interval at the same time, and including primality of
$q$ in the sieve. The lower limit for all $y$ can then
decrease with the precision requested. For a fixed power of
$\log q$, Friedlander and Granville \cite{FG} construct many
exceptional moduli even for a fixed class. Their count of
exceptions does not rule out density one statements.

In \cite[Theorem 9.1]{QL}, an observation of the factorization
of the quotient keeps all except a bounded number of selected
prime factors, which are specified only up to short ranges on
the logarithmic scale. The test of this observation can be
chosen for each modulus. In Theorem~\ref{th:test} a common
test on the \emph{entire} quotient is allowed. The residue
of an individual factor may now matter. For instance a
character of the product need not be nearly constant as
one factor varies through even a short range. In the
example for Theorem~\ref{th:lower}, replacing the local
model by one depending only on the primes dividing $m$
and $q$ would lose the forbidden pairs.

For a different measure of the accuracy of the sieve,
Pei \cite[Theorem 1.6]{Pei} evaluates the Gowers norms
of differences of two such weights and of the difference
with $\Lambda$. There too one sees the effect of omitted
primes. The bilinear estimate in \cite[Theorem 1.2]{Pei}
averages the starting point of the progression and both
factors in the common difference have at least a fixed
power size. Here $b$ is fixed and $Y=Q^{o(1)}$.

\subsect{Plan of proof}
We first isolate two estimates for sums with a longer sieve.
The one for the ordinary prime count is proved directly from
Hughes's theorem on selected primes. The one for unrestricted
weights requires a new argument. We state them together to
separate the counting questions from this difference.
Sections~\ref{sec:losses}--\ref{sec:counts} give the moment
bounds and the proof of Theorem~\ref{th:primes}.
Sections~\ref{sec:transfer}--\ref{sec:sharp} shorten the sieve
and deduce the weighted theorems. In particular, changing the
sieve on the weighted sum does not require any smoothness of
the test. Its proof uses the excluded classes left by the
smaller primes to improve a large sieve bound for the next
block of primes.

The proof of the estimate for unrestricted weights begins
in Section~\ref{sec:typical}. The weight cannot be factored
over the selected primes. We keep it on an edge in a
determinant graph and obtain Fourier cancellation for the
whole integer labeling that edge. Two issues arise. The
integer usually has many small factors, and several primes
of comparable size can occur again along a walk. We deal
with the first using the multiplicity of reduced frequencies
and with the second using simultaneous congruences on a
determinant line.

The determinant method for selected primes goes back
here to OpenAI \cite[Sections 3--5]{PD}. In the one-sided
estimate \cite[Theorem 3.1]{PD} multiplication by a
selected prime must leave the cofactor test unchanged.
See also L\"u, Wang and Wu \cite{LWW} and the major
and minor arc estimates of Lichtman
\cite[Propositions 8.2 and 9.1]{Lichtman} for the binary
Chowla problem.

We use the first version of Hughes's paper throughout.
Its analytic estimates and the proofs below should be
treated as proposed arguments. The proof for arbitrary
weights uses parts of his proof with changes made
explicit below. His Theorem~36 by itself does not allow
the arbitrary weights.

%% file: two.tex
\section{Two estimates with a longer sieve}\label{sec:two}
An arbitrary power of $L^{-1}$ in the error will be available
on most quotients. The other quotients are controlled by
positive estimates. It matters that we choose the quotients
before summing over the moduli.

In the next two propositions fix $C,D>0$ and $0<\delta<1/10$.
Write $X=QY$. For a set $\cE$ of integers in $(Y,2Y]$ we will
need the bound
\begin{equation}\label{eq:density}
      |\cE\cap J| \ll |J| t^{-1+\delta}
   \quad (J\subseteq(Y,2Y],\ |J|\ge Y L^{-D}),
\end{equation}
where $t$ is specified in each proposition. The analytic
estimate for a weight $\xi_0$ is
\begin{equation}\label{eq:good}
 \sum_{q\sim Q}\left|\sum_{m\in I}\xi_0(m)g(qm+b)\right|
                       \ll X L^{-C}
       \qquad (I\subseteq(Y,2Y]).
\end{equation}
It is uniform in the indicated intervals. We use $g=\Lambda-
\Lambda_w$ with $w=L^B$, $B$ a sufficiently large fixed
constant. The estimates also hold for $g=\mu,\lambda$.
The parameters $B$ and the threshold for $t$ can depend
on the fixed data.

\begin{prop}\label{prop:unweighted}
For $L\le Y\le 2Q^2$ put $t=\min(s,L^{1/4})$, where
$s=\log Y/\ell$. For all sufficiently large $t$ there
is a set $\cE$ as in \eqref{eq:density} such that for any
multiplicative $\xi:\mathbb N\to\mathbb D$ there is a
weight $\xi_0$ of modulus at most one agreeing with $\xi$
off $\cE$ and satisfying \eqref{eq:good}.
\end{prop}

\begin{prop}\label{prop:arbitrary}
Under \eqref{eq:size} put $t=s$. For all sufficiently
large $s$ there is a set $\cE$ as in \eqref{eq:density}
such that for \emph{every} $\xi:\mathbb N\to\mathbb D$
the weight $\xi_0=\xi\ind_{m\notin\cE}$ satisfies \eqref{eq:good}.
\end{prop}

Both statements allow $B$ to be increased after the other
choices. The size of $C$ can be chosen independently of
$\delta$ and $D$. We will first work along sequences with
$t\to\infty$ when proving these propositions. This suffices
for the stated uniformity. A failure at arbitrarily large
$t$ and arbitrarily large implied constants would give such
a sequence.

We use \eqref{eq:good} in its dual form with the absolute
values removed and a factor $\gamma(q)$ of modulus at most
one inserted. For example, suppose that $m=dv$ and
$\xi_0(m)$ is a sum of products $u(d)f(v)$ over such
factorizations. Then the weight on the cofactor $n$ of
$d$ in $mq$ becomes
\[
           \Gamma(n)=\sum_{\substack{qv=n\\q\sim Q}}
                                      \gamma(q) f(v).
\]
It is here that one can use the freedom to choose $\gamma$.
If $\xi_0(dv)$ depends jointly on $d$ and $v$, the same
argument would require a family of cofactor weights indexed
by $d$. This is the issue in Proposition~\ref{prop:arbitrary}.

%% file: inputs.tex
\section{When the weight factors}\label{sec:inputs}
We prove Proposition~\ref{prop:unweighted}. The use of
cofactors goes back here to \cite{KC,BB}. Compare the use
of four interlaced selections in \cite{QL}. A single family
of sufficiently wide bands will suffice for the exponent
with $\delta$ in \eqref{eq:density}.

\subsect{Input from Hughes}
Take $x\asymp X$. We recall the special case of
\cite[Theorems 12 and 36]{Hughes} that we need. Fix $c\ge2$,
$\vartheta=1/3$, $\kappa=1/12$ and a precision $C'>0$.
There are constants $K_0,B_0',C^\flat$ such that the following
holds. Take bands of primes
\[
  \cP_i=(\exp u_i,\exp(cu_i)],\qquad u_{i+1}=8c u_i,\qquad
  C^\flat\log\log x\le u_1\le(\log x)^\kappa ,
       \quad c u_i\le(\log x)^\vartheta .
\]
Here and below a band denotes the primes in the indicated
interval. For any set $T$ of $K_0$ indices, write $\cA_T$
for the products $d$ of one prime from each of the bands in
$T$. Uniformly for $|\alpha(p)|\le1$,
\begin{equation}\label{eq:hughes}
 \sum_n\left|\sum_{\substack{d\in\cA_T\\x<dn+b\le2x}}
                     g(dn+b)\prod_{p\mid d}\alpha(p)\right|
                  \ll x(\log x)^{-C'} .
\end{equation}
In the prime case one requires
$(\log x)^{B_0'}\le w\le\exp((\log x)^{1-\kappa})$.
Our choice of $B$ can meet this requirement for
all $x\asymp X$, since $L\ll\log x\ll L$.

\subsect{Which prime to take}
Let $0<\delta_1<\delta/4$. Choose $c$ so large that
\[
      (1-\delta_1)\frac{\log c}{\log(8c)}>1-\delta/2.
\]
We work with $u_1=C_1\ell$ for a fixed sufficiently large
$C_1$ after choosing the precision in \eqref{eq:hughes}.
Use the initial bands with $cu_i\le\ell t^{1-\delta_1}$.
These are allowed at every $x\asymp X$ above. Their number is
\[
       M=\frac{(1-\delta_1)\log t}{\log(8c)}+O(1).
\]
Say a band occurs in $m$ if a prime of that band divides $m$.
Take for $\cE$ the integers $m\sim Y$ with fewer than $K_0$
bands occurring, together with the multiples of squares
of primes from the bands.

Write $\omega_i(v)$ and $\Omega_i(v)$ for the number of
prime factors of $v$ in $\cP_i$ without and with multiplicity,
respectively. For $|T|=K_0$ let
\[
 f_T(v)=\xi(v)
       \ind_{\omega_i(v)=0\ \mathrm{for}\ i\le\max T,\ i\notin T}
               \prod_{i\in T}\frac1{1+\Omega_i(v)},\qquad
 \xi_0(m)=\sum_T\sum_{\substack{dv=m\\d\in\cA_T}}
                   f_T(v)\prod_{p\mid d}\xi(p).
\]
For a given $m$ only the first $K_0$ bands occurring in it
can form $T$. In each selected band we average over the
possible chosen primes. The total absolute weight is at most
$\prod_{i\in T}\omega_i(m)/\Omega_i(m)\le1$.
For example, if two distinct primes in a chosen band each
occur once in $m$ and there are no others in the band, the
two ways to take one each carry a factor $1/2$. Off $\cE$,
multiplicativity therefore gives exactly $\xi_0(m)=\xi(m)$.

\subsect{Cost of the excluded set}
Take $J$ as in \eqref{eq:density}, of length $N$. Then
$N=Y^{1-o(1)}$. The upper endpoint of all the bands is
$Y^{o(1)}$. The squares cost $O(N\exp(-u_1))$ by summing
over their multiples. For each of the $O((1+M)^{K_0})$
possible sets of fewer than $K_0$ indices, exclude the
primes in all other bands. The sum of their reciprocals is
$M(\log c+o(1))$ by Mertens' theorem. We obtain the upper
bound
\[
   \ll N(1+M)^{K_0}
           \left(\exp(-M(\log c+o(1)))+t^{-3}\right)
   \ll N t^{-1+\delta}.
\]
Indeed, truncate inclusion-exclusion at an even order
$k\asymp C_2\log t$. The tail of the main term is bounded
by the exponential series from degree $k$ with argument
$O(\log t)$ and is $O(t^{-3})$ for $C_2$ large enough.
The number of errors of size at most one is at most
$\exp(O(k\ell t^{1-\delta_1}))=Y^{o(1)}$.
This also gives the claimed bound for any translation of
the interval within $(Y,2Y]$.

\subsect{Applying the input}
Use the dual form of \eqref{eq:good}. Split $qm+b$
into a bounded number of intervals $(x,2x]$ with
$x\asymp X$, covering the full range. The selection above is
independent of this split. Separate the condition $dv\in I$
by the truncated Perron formula with half-integer endpoints
and height $X^3$, as in \cite[Lemma 21]{Hughes}. For
$1\le dv\ll X$ this has error $O(X^{-2})$ per term and
an integral kernel of $L^1$ norm $O(L)$. At frequency
$\tau$ use $\alpha(p)=\xi(p)p^{i\tau}$ and
\[
      \Gamma(n)=\sum_{qv=n,\,q\sim Q}\gamma(q) f_T(v)v^{i\tau}.
\]
The bound $|\Gamma(n)|\le\tau_2(n)$, with $\tau_j$ the
ordered $j$-fold divisor function, is enough. For each
frequency and $T$ the contribution of
$\tau_2(n)>L^{C_3}$ is at most
\[
       \ll L^{1-C_3}\sum_{a\le 3x}\tau_2(a)^3\ll X L^{8-C_3},
\]
on grouping $a=dn$. Take $C_3>C+12$ and $C'=C+C_3+5$
in \eqref{eq:hughes}. The remaining weight divided by
$L^{C_3}$ has modulus at most one. Since the number of sets
$T$ is $L^{o(1)}$ for the resulting fixed $K_0$, the integral
and the sum over $T$ give \eqref{eq:good}. This proves
Proposition~\ref{prop:unweighted}.

%% file: losses.tex
\section{Sieving in the modulus}\label{sec:losses}
For fixed $m$ the condition that $qm+b$ be prime can be
sieved in $q$, a long variable. For high moments we need a
sieve for a growing number of such forms. We will also
need the variant with $q$ itself prime. The approach by
moments comes from \cite[Lemma 4.16 and Proposition 4.17]{BB}
and \cite[Proposition 2.6]{BBmore}. We use the treatment
of the dependence on the order of the moment in
\cite[Sections 6 and 8]{QL}, allowing a
small loss in the exponent of the density of an arbitrary
set. We give details, since a power of $\ell$ lost at the
start of the argument would affect our shortest ranges.

Write $\omega$ for the measure giving the chosen norm.
Its mass at each integer $q\sim Q$ is $1/Q$ for the
first measure and $(L/Q)\ind_{q\ {\rm prime}}$ for the
second. Both have bounded total mass. Put
$\Lambda'(n)=(\log n)\ind_{n\ {\rm prime}}$ and assume
$L\le Y\le 2Q^2$. The letter $p$ will always denote a prime.
Fix $C_0>0$ and take $w=L^B$ with $B>1$ fixed.

\begin{lem}\label{lem:sieve}
Let $W$ be $\Lambda'$ or $\Lambda_w$.
For $1\le j\le C_0\ell$ and distinct integers
$m_1,\ldots,m_j\sim Y$, put
\[
   \Delta=\abs{b\prod_i m_i\prod_{i<i'}(m_i-m_{i'})}.
\]
Then for either measure,
\begin{equation}\label{eq:kforms}
  \int\prod_{i=1}^j W(qm_i+b)\dd\omega(q)
   \le (Cj)^j\prod_{\substack{p\le 2(j+1)\\\text{or }p\mid\Delta}}
                (1-1/p)^{-j-1}+Q^{-2/3}
\end{equation}
with $C$ independent of $j$.
\end{lem}

\begin{proof}
First suppose $W=\Lambda'$. Set $k=j$ for the measure
on integers and $k=j+1$ for the measure on primes,
including the linear form $q$ in the second case. For
$2(j+1)<p\le z=Q^{c/k}$, $p\nmid\Delta$, there are exactly
$k$ distinct classes to exclude. All the primes we are
counting exceed $z$. We take $c>0$ a sufficiently small
absolute constant.

Here is the upper sieve bound we use, also in the next case.
Write $g(p)$ for the fraction of excluded classes, zero
elsewhere. With $\mu^2$ imposing squarefreeness put
\[
 \cJ=\sum_{d\le Q^{1/10}}\mu^2(d)
                      \prod_{p\mid d}\frac{g(p)}{1-g(p)}.
\]
Selberg's sieve \cite[Theorem 4.1]{Sieve} bounds the number
of survivors by
\[
  Q/\cJ+O\left(\sum_{d\le Q^{1/5}} (3k)^{\omega(d)}\right)
                      =Q/\cJ+O(Q^{1/5+o(1)}).
\]
Here $\omega(d)$ denotes the number of distinct prime
factors. The counting remainder on a squarefree $d$ is
at most $k^{\omega(d)}$. The displayed error follows
by comparison with $\tau_{3k}(d)$ and
$\sum_{d\le R}\tau_j(d)\le R(1+\log R)^{j-1}$.
Select each prime independently with probability $g(p)$.
Then $\cJ\prod_p(1-g(p))$ is the probability that the
product is at most $Q^{1/10}$. The expected logarithm is
at most $k(\log z+O(1))\le L/20$. Thus
$\cJ^{-1}\le2\prod_p(1-g(p))$.
Using $1-k/p\le(1-1/p)^k$ and Mertens' theorem gives
\[
  \prod_p(1-g(p))\le (C/\log z)^k
      \prod_{\substack{p\le 2(j+1)\\\text{or }p\mid\Delta}}
                      (1-1/p)^{-k}.
\]
The $j$ weights cost at most $(4L)^j$, and the second
measure costs an extra $L$. Since $k^k\le C^j j^j$ the
claim follows.

For $\Lambda_w$ use the same exclusions only up to $w$.
In the prime modulus case exclude also the single class
$q=0\bmod p$ for every $w<p\le Q^c$. The expected logarithm
is now at most $k(\log w+O(1))+cL+O(1)\le L/20$.
The product bound has $(C/\log w)^k$ in place of
$(C/\log z)^k$ and in the prime modulus case a further
factor $C\log w/L$. Since the weights are $O(\log w)$,
this proves \eqref{eq:kforms}. In both cases the sieve
remainder after normalization is $O(Q^{-4/5+o(1)})$.
\end{proof}

\begin{lem}\label{lem:disc}
Suppose $J\subseteq(Y,2Y]$ has length $N\ge Y^{3/4}$, and
$\cB$ is a subset of its integers of cardinality $\rho N$.
For $0<\sigma<1$, the sum of the product on the right
of \eqref{eq:kforms} over the distinct $m_i\in\cB$,
divided by $N^j$, is at most
\[
                 (C_{b,\sigma}\log(2j))^j \rho^{j(1-\sigma)} .
\]
\end{lem}

\begin{proof}
Let $J_0=j(j+1)/2$, $a_0=(j+1)J_0/\sigma$ and
$u=10(1+|b|+a_0)^2$. Count all primes up to $u$ once,
before separating the factors of $\Delta$. By Mertens'
theorem their cost is at most
$(C_{b,\sigma}\log(2j))^{j+1}$, which can be bounded
by the same expression with exponent $j$ on increasing
the constant. Put
\[
               f(n)=\prod_{\substack{p\mid n\\p>u}}(1-1/p)^{-1}
                  \quad(n\ne0).
\]
The coefficients $g=f^{a_0}*\mu$ on positive integers are
nonnegative, supported on squarefree integers, and
$g(p)\ll a_0/p$ for $p>u$, zero otherwise. Hence
\[
         \sum_d g(d)/\sqrt d\le \exp(O(a_0/\sqrt u))\ll1.
\]
The average of $f(m)^{a_0}$ over $m\in J$, divided by $N$
when written as a sum, is $O(1)$. Indeed count the multiples
of $d$ by $N/d+1$ and use $\sqrt{2Y}/N\ll1$ for the
remainder. The same bound with normalization $N^2$ holds
for nonzero differences of two such integers.

Apply H\"older with $J_0$ factors, one for each $m_i$ and
each difference. It gives
\[
   N^{-j}\sum_{m_i\in J}^{\rm distinct}
                  f(\Delta)^{(j+1)/\sigma}\ll C^j ,
\]
where counting unused coordinates costs at most
$(1+1/N)^j$. A final application of H\"older to restrict
all coordinates to $\cB$ gives the result.
\end{proof}

%% file: sieve.tex
\section{Fixed and growing moments}\label{sec:sieve}
\begin{lem}\label{lem:mom}
With $J,N,\cB,\rho,\sigma$ as in Lemma~\ref{lem:disc}
and $W=\Lambda$ or $\Lambda_w$, for any integer
$1\le r\le C_0\ell$,
\begin{equation}\label{eq:mom}
 \int\left(\frac1N\sum_{m\in\cB} W(qm+b)\right)^r\dd\omega(q)
 \le Q^{-1/4}
   +\sum_{j=1}^r
       \left(\frac{4r^2 L}N\right)^{r-j}
       (C_{b,\sigma} j\log(2j))^j \rho^{j(1-\sigma)} .
\end{equation}
\end{lem}

\begin{proof}
For $\Lambda'$ or $\Lambda_w$ expand the power.
An ordered tuple with $j$ distinct entries gives a partition
into $j$ blocks. There are at most $r^{2(r-j)}$ such partitions,
by merging two blocks at a time starting with singletons.
Each repeated entry costs at most $4L$, and the normalization
leaves $N^{j-r}$. Apply Lemmas~\ref{lem:sieve} and
\ref{lem:disc}. The total errors in powers of $Q$ are at
most $Q^{-2/3+o(1)}$.
To restore the higher prime powers in $\Lambda$, count
at most $(QY)^{1/2+o(1)}$ pairs $(q,m)$ giving such powers,
by counting divisors of $qm$. The difference of the two
moments is at most
\[
   \frac{L(10L)^r}{QN}(QY)^{1/2+o(1)}
                \le Q^{-1/2+o(1)}
\]
by factoring the difference of the powers.
\end{proof}

We give the passage from \eqref{eq:good} and \eqref{eq:density}
to moment estimates in a form that also handles short intervals.
Take $0<\eps<1/4$. We may shrink $\eps$ in all our assertions.
Let $\cE,\xi_0$ be as in either proposition of
Section~\ref{sec:two}. In this section take $\delta,\sigma<\eps/40$.

\subsect{On one interval}
For $t$ sufficiently large and $J$ of length $N\ge Y L^{-D}$
define
\[
            U_q(J;\xi,g)=\frac1N\sup_{I\subseteq J}|E_q(I;\xi,g)|.
\]
For $g=\Lambda-\Lambda_w,\mu,\lambda$ and the difference
$\xi-\xi_0$ one has
\begin{equation}\label{eq:bad}
        \norm{U_q(J;\xi-\xi_0,g)}_r
              \ll r\log(2r)t^{-1+\eps/4}
          \qquad(1\le r\le C_0\ell,\ r\in\mathbb N).
\end{equation}
Indeed, use the whole cell $J$ with positive weights on
$\cE$. For the bounded functions \eqref{eq:density} suffices.
For the other two weights $\rho\ll t^{-1+\delta}$ in
\eqref{eq:mom}, and $4r^2 L/N\le t^{-2}$ for large $t$
since $Y=L^s$, $s\ge t$. The $r$-th root of $Q^{-1/4}$
is negligible. These facts give \eqref{eq:bad}.

For any fixed $C_4>0$ we also have
\begin{equation}\label{eq:cellgood}
           \norm{U_q(J;\xi_0,g)}_1\ll L^{-C_4}
\end{equation}
by taking $C$ in \eqref{eq:good} sufficiently large in terms
of $D,C_4$, then $B$ sufficiently large.
In detail, use $O(L^M)$ equally spaced endpoints in $J$.
Every initial interval differs from a grid prefix by a sum
bounded after normalization by $O(L^{1-M}+L/N)$. For the
maximum over the grid, sum the bounds \eqref{eq:good} at all
endpoints, losing at most another $L$ for the measure on
primes and $L^D$ for normalization. Intervals are differences
of prefixes. Choose $M$ and $C$ in this order.

Thus, for $J=(Y,2Y]$ under \eqref{eq:size} and $r\ge1$
fixed,
\begin{equation}\label{eq:fixedw}
             \norm{U_q(J;\xi,g)}_r \ll s^{-1+\eps/4}.
\end{equation}
Use Proposition~\ref{prop:arbitrary} in
\eqref{eq:cellgood} with $C_4$ large for that fixed $r$
and the trivial $O(L)$ supremum bound.
For bounded $s$ use \eqref{eq:mom} on the entire interval
with $N=Y\ge L$. Nonintegral fixed moments follow on
increasing the order and using H\"older.

\subsect{One set of exceptions}
For $V$ in \eqref{eq:v} suppose $t\ge V$. We now vary $Y$
over the appropriate dyadic scales of either proposition in
Section~\ref{sec:two}. For each, use $\lceil e^{DV}\rceil$
equal cells in $(Y,2Y]$. Take the density and analytic estimates
with $D+2$ in place of $D$. With \eqref{eq:exceptions} we claim
that on all cells at all these scales
\begin{equation}\label{eq:simw}
                    U_q(J;\xi,g)\ll V t^{-1+\eps}.
\end{equation}
Here the weights may vary with the scale. In the case
of Proposition~\ref{prop:unweighted} they must be multiplicative.

For \eqref{eq:bad} use the smallest even $r$ at least
$C_5(1+V/\log t)$. Then $r\log(2r)\ll_{C_5} V$ and we
can take $C_0$ sufficiently large. By Markov's inequality
the cost for each cell in each measure is
\begin{equation}\label{eq:union}
      \ll t^{-\eps r/2}\le t^{-10}\exp(-(A+D+6)V)
\end{equation}
on choosing $C_5$ sufficiently large. This is summable at
the required precision. Indeed there are $O(\ell)$ dyadic
$Y$ per unit of $s$ when $t=s$, and $\ell\le e^V$.
For the remaining $O(L)$ scales with $t=L^{1/4}$ the term
$t^{-10}$ suffices. For \eqref{eq:cellgood} use only the first
moment with $C_4>A+D+6$. This avoids requesting the estimate
\eqref{eq:good} at a precision increasing with $r$.
This proves \eqref{eq:simw}. A union over the two measures
is unnecessary. The same set of violating moduli is bounded
in each measure.

%% file: counts.tex
\section{Prime counts above a common threshold}\label{sec:counts}
We prove Theorem~\ref{th:primes} before considering the
arbitrary weights. The only analytic input specific to
the quotient in this proof is \eqref{eq:hughes}.

\begin{proof}[Proof of Theorem~\ref{th:primes}]
Take $\eps<\min(1/4,\eta/(2(1+\eta)))$ and put
$s_0=V^{1+\eta}/3$. Use \eqref{eq:simw} from
Proposition~\ref{prop:unweighted} with $\xi=1$ and
$g=\Lambda-\Lambda_w$ for all dyadic
$L^{s_0}\le Y\le 2Q^2$. For large $Q$ we have $s_0\ge V$.
Write $N$ for the length of a cell $J_0$ at this scale.
On the moduli retained, for every $I\subseteq J_0$,
\begin{equation}\label{eq:primegood}
  \left|\sum_{m\in I}(\Lambda-\Lambda_w)(qm+b)\right|
                    \ll N V^{-\eta/2}
\end{equation}
because $V t^{-1+\eps}\ll V^{-\eta/2}$.
We can use $\Lambda'$ here as well. In fact the estimate
for the higher powers at the end of Lemma~\ref{lem:mom}
with $r=1$ applies to the whole cell. Markov's inequality
and a union over $O(L^{D+1})$ cells suffice.

If $(q,b)=1$, sieving $m$ excludes one class for each
$p\le w$ with $p\nmid q$ and none otherwise. By the
fundamental lemma of the sieve \cite[Theorem 3.6]{Sieve},
at level $\sqrt N$,
\begin{equation}\label{eq:densitysieve}
   \sum_{m\in I}\Lambda_w(qm+b)
     =|I|\prod_{p\le w,\ p\mid q}\frac p{p-1}
            \big(1+O_B(e^{-c_B s})\big)+O(\sqrt N\log w)
\end{equation}
with $c_B>0$. Indeed the level parameter is
$\log(\sqrt N)/\log w\gg_B s$, since
$\log N=s\ell+O(D\ell+1)$ and $s\ge s_0\to\infty$.
The counting remainder for each squarefree divisor in
the sieve is at most one. A prime $p>w$ dividing $q$
contributes to a sum of reciprocals $\ll L/w$.
Taking $B>5$ gives
\[
  \sum_{m\in I}\Lambda'(qm+b)
        = |I|\,\frac q{\vp(q)}
                  +O\left(N\frac q{\vp(q)}V^{-\eta/2}\right).
\]
The cost of a boundary cell is measured in units of its
length, regardless of how short the intersection with $I$ is.

First take $qL^{2s_0}\le y\le Q^3/2$ and
$y e^{-DV}\le\Delta\le y$. The preimage of $(y,y+\Delta]$
in $m$ has length $\Delta/q$ and meets a bounded number
of these dyadic scales with $Y\asymp y/q$.
The total length of the cells it meets is $O(\Delta/q)$.
This proves the required estimate for the sum of $\log p$.
Throughout this interval $\log p=(\log y)(1+O(1/L))$ and
the prime number theorem with its classical remainder gives
$\pi((y,y+\Delta])=(\Delta/\log y)(1+O_D(1/L))$.
We obtain \eqref{eq:pnt} in this range.

For $y>Q^3/2$ use Bombieri--Vinogradov with the maximum
over prefixes \cite[p.~529, (1)]{PPS} and partial summation.
For $X=2^j Q^3$, $j\ge0$, and any $C_6>0$,
\[
    \sum_{\substack{q\sim Q\\(q,b)=1}}
      \sup_{z\le 2X}\abs{\pi(z;q,b)-\pi(z)/\vp(q)}
                            \ll X(\log X)^{-C_6}.
\]
For $X/2\le y\le X$ the expected count on the shortest
interval is $\gg X e^{-DV}/(Q\log X)$.
After division by this bound, Markov's inequality at
threshold $V^{-\eta/2}$ costs
$\ll Q V^{\eta/2} e^{DV}(\log X)^{1-C_6}$ exceptions
on that scale. The sum over $j\ge0$ is admissible in both
parts of \eqref{eq:exceptions} for $C_6>A+D+6$.

For $y\ge q L^{3s_0}$ sum the result for successive halves
of $(0,y]$, stopping with a remainder of length at most
$2q L^{2s_0}$. Its count is $O(1+L^{2s_0})$ by counting
integers in the progression. Its expected count is
$O(1+L^{2s_0}\ell)$ using $q/\vp(q)\ll\ell$. Both are
negligible compared with $\pi(y)V^{-\eta/2}/\vp(q)$.
This proves \eqref{eq:pnt} for the prefix as well.
\end{proof}

%% file: transfer.tex
\section{Sieve weights on two sets of residues}\label{sec:transfer}
For $\xi=1$ the count in \eqref{eq:densitysieve} uses
only the number of forbidden classes. A general test may
select one such class, so that counting them is insufficient.
We will compare two sieves directly. The shorter one will
retain all primes up to the desired threshold.

\begin{prop}\label{prop:change}
Let $w=L^B$, $B>1$ fixed, $2\le z\le w$, $w^{10}\le Y\le 2Q^2$
and $J\subseteq(Y,2Y]$ have length $N$. For
$2\le r\le C_0\ell$ an even integer, put
$h(r)=r\log(2r)$ for the measure on integers and $h(r)=r$
for the measure on primes. Then
\begin{align}
  \left\|\frac1N\left| E_q(J;\xi,\Lambda_w-\Lambda_z)
                                      \right|\right\|_r
       &\ll h(r)/z &&(N\ge w^5),                                      \label{eq:short}\\
      \norm{U_q(J;\xi,\Lambda_w-\Lambda_z)}_r
       &\ll h(r)/z &&(N\ge Y^{3/4}).                                    \label{eq:max}
\end{align}
Both bounds hold under either measure, uniformly over
$\xi:\mathbb N\to\mathbb D$. Constants can depend on $C_0,B,b$.
\end{prop}

We first replace the residues of $q$ up to $w$ by independent
ones. For the first measure we take a uniform residue at each
prime, and for the second a uniform unit. Write $\E_*$ for
expectation in the appropriate model. Only values of
$\Lambda_u(qm+b)$ with $u\le w$ are needed in this model,
so all expressions involving $q$ there are functions of
these residues. Assume $N\ge w^5$ and put $F(q)=N^{-1}E_q(J;\xi,\Lambda_w-\Lambda_z)$.

\begin{lem}\label{lem:transfer}
For either measure and the corresponding model,
\[
   \int|F(q)|^r\dd\omega(q)
             \ll \E_*|F|^r+\exp(-c\ell^3)
\]
for a constant $c>0$.
\end{lem}

\begin{proof}
Expand $F^{r/2}\overline F^{\,r/2}$. The sum of the moduli
of the scalar coefficients, including the normalizations
of the sieve weights, is at most $(C\log w)^r$. Each test
in the expansion excludes at most $r$ classes of $q$ at each
prime $p\le w$, unless the entire test is zero. We may also
require that $q$ be a unit at all these primes by adding at
most one excluded class at each. For any $d$ prime to all
$p\le w$, the number of multiples of $d$ in $(Q,2Q]$
passing one such test is its density on all residues times
$Q/d$, with error
\begin{equation}\label{eq:trunc}
       \ll (Q/d)\exp(-c_1\ell^3)+Q^{o(1)} .
\end{equation}
Indeed, use the two Bonferroni bounds at consecutive orders
about $k=\lfloor\ell^3\rfloor$. The gap in density is bounded
by
\[
           \frac1{k!}\left((r+1)\sum_{p\le w}1/p\right)^k
                   \le\exp(-c_1\ell^3).
\]
The number of errors of size at most one is
$(2(r+1)w)^{O(k)}=Q^{o(1)}$. This proves the assertion for
the first measure on taking $d=1$ without the unit condition.

For the measure on primes we retain the unit condition
at the small primes and use Selberg weights on the larger
ones. Let $\lambda_d$, $\lambda_1=1$, be the upper sieve
coefficients inside the Selberg square for $d\le Q^{1/10}$
supported on squarefree products of primes in $(w,Q^{c_2}]$.
They have $|\lambda_d|\le 2^{\omega(d)}$ and
\[
    \sum_{d,d'}\frac{\lambda_d\lambda_{d'}}{[d,d']}
                        \ll\frac{\log w}L.
\]
Here $[d,d']$ denotes the least common multiple. The last
sum is $1/\cJ$ for the sieve of one class on these primes,
bounded as in Lemma~\ref{lem:sieve} for $c_2$ small enough.
The coefficient bound follows from the optimal weights in
the proof of \cite[Theorem 4.1]{Sieve}, by bounding the
restricted sum in the numerator by $\cJ$ and using
$d/\vp(d)\le 2^{\omega(d)}$.

Before expanding $|F|^r$, majorize the indicator of a prime
$q$ by the unit condition times $(\sum_{d\mid q}\lambda_d)^2$.
Apply \eqref{eq:trunc} with $[d,d']$ in place of $d$.
The main term including the normalization of the measure
is
\[
    L \prod_{p\le w}(1-1/p)
          \left(\sum_{d,d'}\frac{\lambda_d\lambda_{d'}}{[d,d']}\right)
              \E_*|F|^r\ll\E_*|F|^r.
\]
In the error we can use
$\sum_{d,d'}|\lambda_d\lambda_{d'}|/[d,d']\ll L^8$
by an Euler product. The term $Q^{o(1)}$ in
\eqref{eq:trunc} has at most $Q^{1/5}$ pairs of coefficients
of size $Q^{o(1)}$. The errors therefore still give
$O(\exp(-c\ell^3))$ once the scalar coefficients are included.
\end{proof}

%% file: short.tex
\section{The cost of revealing one more prime}\label{sec:short}
Work in either independent model. We may suppose
$z\ge\max(2,|b|)$. Changing a smaller $z$ to this value
costs $O_b(1)$, which is admissible.
For $z\le u\le w$ let $\cF_u$ be the information in the
residues through $u$ and define
\[
  M_u(m)=\E_*(\Lambda_w(qm+b)\mid\cF_u)
                =\Lambda_u(qm+b) D_u(m).
\]
Here $D_u(m)$ is the product over $u<p\le w$ of local
means. At $p\mid m$ the mean is $p/(p-1)$. At $p\nmid m$
it is one for uniform residues, and $1-1/(p-1)^2$ for
uniform units. Thus, writing
\[
          D_u^+(m)=\prod_{\substack{u<p\le w\\p\mid m}}\frac p{p-1},
\]
we have $0\le D_u(m)\le D_u^+(m)$ and
\begin{equation}\label{eq:D}
           \frac1N\sum_{m\in J}|D_z(m)-1|\ll 1/(z\log(2z)) .
\end{equation}
Indeed, for $D_z^+-1$ expand in divisors with coefficients
$1/\vp(d)$ on squarefree products of primes in $(z,w]$,
$d>1$. The sum with weights $1/d$ is $O(\sum_{p>z}p^{-2})=O(1/(z\log(2z)))$
by the Chebyshev bound for primes.
The errors in counting multiples cost
$O(N^{-1}\sum_{d\le2Y}1/\vp(d))=O((\log Y)/N)$.
The omitted factors in $D_z/D_z^+$ cost $O(\sum_{p>z}p^{-2})$
times the bounded mean of $D_z^+$. In particular the
replacement of $M_z$ by $\Lambda_z$ in the normalized sum
costs $O(1/z)$ deterministically.

\subsect{A block of primes}
For $z\le P<w$ put $P'=\min(2P,w)$. In the range
$P<p\le P'$ let $p^-$ indicate the information just before
$p$. Set
\[
 F_p(m)=\xi(m)M_{p^-}(m),\qquad
 X_p=\frac1N\sum_{m\in J}\xi(m)(M_p(m)-M_{p^-}(m)).
\]
In the uniform residue model the increment is
\begin{equation}\label{eq:inc}
 X_p=\frac1N\sum_{\substack{m\in J\\p\nmid m}} F_p(m)H_p(m,q),
 \qquad
 H_p(m,q)=\frac{1-p\ind_{qm=-b\bmod p}}{p-1}.
\end{equation}
In the unit model the multiplier is instead
\[
  \frac{H_p-\E_*H_p}{1-1/(p-1)^2}
       =\frac{1-(p-1)\ind_{qm=-b\bmod p}}{p-2}.
\]
Indeed, one of the $p-1$ allowed residues is excluded
and $p\ge3$. The denominator on the left accounts for
the local mean already included in $F_p$.

\subsect{Using the classes already excluded}
We want to save the factor $\log P$ that the pointwise
bound for $\Lambda_{p^-}$ would cost. Conditional on the
residues through $P$ put
\[
          S_P=\prod_{\substack{t\le P\\q_t=0}}\frac t{t-1},
\]
where $t$ runs over primes and $q_t$ is the residue of $q$
modulo $t$. If $q_t\ne0$, one class of $m\bmod t$
is forbidden by $q_t m+b=0\bmod t$.
Say that $m$ survives if it avoids all these classes.
The coefficients $F_p$ are supported on survivors,
as are $F_*(m)=\xi(m)M_{P'}(m)$.

\begin{lem}\label{lem:sparseLS}
Let $a(m)$ be supported on the survivors in $J$ and put
$A(\alpha)=\sum_m a(m)e(\alpha m)$, $e(v)=\exp(2\pi i v)$.
For $N\ge P^4$ one has
\[
    \sum_{P<p\le2P}\sum_{j=1}^{p-1}|A(j/p)|^2
               \ll\frac{N S_P}{\log(2P)}\sum_m|a(m)|^2 .
\]
The number of survivors in a progression of at most
$N_1$ consecutive terms with step coprime to all primes
through $P$ is $O(N_1S_P/\log(2P))$ when $N_1\ge P^2$.
\end{lem}

\begin{proof}
Use the usual large sieve argument for a sifted set,
translating the additional frequencies by $j/p$.
For the local inequality see, for instance,
\cite[Theorem 3.1 and its proof]{Ramare}.
For squarefree $d\le P$ supported on primes with $q_t\ne0$
let $h_d$ represent the forbidden classes at all $t\mid d$.
On the support of $a$ the Ramanujan sum at $m-h_d$
equals $\mu(d)$, since each prime factor contributes $-1$.
Thus by Cauchy
\[
     \frac{|A(\alpha)|^2}{\vp(d)}
               \le\sum_{k\bmod d}^{*}|A(\alpha+k/d)|^2 .
\]
For $\alpha=j/p$ the frequencies on the right over all
$p,j,d,k$ are distinct. Their reduced denominator $pd$
determines $p$ as its only prime factor above $P$.
It then determines $d$, and reduction gives the two
numerators separately. The separation is at least
$1/(4P^4)$. Apply the additive large sieve \cite[Chapter 7]{IK}.
The factor on the left satisfies
\[
   \sum_d\frac1{\vp(d)}
        \ge\sum_{\substack{n\le P\\q_t\ne0\ {\rm for\ all}\ t\mid n}}
                     \frac1n
        \ge S_P^{-1}\sum_{n\le P}\frac1n .
\]
Indeed group by the radical for the first inequality
and remove the factors supported on primes with $q_t=0$
for the second. To count survivors use the progression
index, in which the same number of classes is forbidden.
Take the indicator of the survivors and just the frequency
$\alpha=0$, so that the separation is at least $P^{-2}$.
\end{proof}

For $u\ge P$, $i=1,2$ and $N\ge w^5$ we have
\begin{equation}\label{eq:Dplus}
    \sum_{m\in J}\big(D_u^+(m)^i-1\big)
        \ll \frac{N}{P\log(2P)}+\log^3(2Y).
\end{equation}
As in \eqref{eq:D} expand in divisors, now with local
coefficients $(1-1/t)^{-i}-1$ for primes $t>u$.
Their sum with weights $1/d$, apart from $d=1$, is
$O(\sum_{t>P}t^{-2})=O(1/(P\log(2P)))$ by the Chebyshev
bound for primes. Their sum up to $2Y$ is $O(\log^3(2Y))$
by the Euler product. The same bound with $N/p$ holds
on a nonzero class modulo $p\in(P,P']$ by counting only
divisors prime to $p$. For the zero class it holds when
$p\le u$, since no divisor uses $p$. The remainder is
admissible here since $N\ge w^5$, $w=L^B$, $B>1$.

Use Lemma~\ref{lem:sparseLS} for the constant part of
$D_u^+(m)^i$ and \eqref{eq:Dplus} for the excess.
Since $\Lambda_{p^-},\Lambda_{P'}\ll\log(2P)$ this gives
\begin{equation}\label{eq:terminalmass}
  \sum_{m\in J}|F_*(m)|^2\ll NS_P\log(2P),\qquad
  \sum_{m\in J}|F_p(m)|\ll NS_P .
\end{equation}
On any nonzero class modulo $p$ the sum of $|F_p|$ is
$O(NS_P/p)$, and the same holds for $|F_*|$ on the zero
class. Hence \eqref{eq:inc} and its unit variant give
\begin{equation}\label{eq:incbound}
                         |X_p|\ll S_P/P .
\end{equation}

\subsect{Conditional variances}
Let $V_p=\E_*(|X_p|^2\mid\cF_{p^-})$.
For uniform residues one has
\begin{equation}\label{eq:var}
 V_p=\frac1{(p-1)^2}\sum_{j=1}^{p-1}
      \left|\frac1N\sum_{\substack{m\in J\\p\nmid m}}
                         F_p(m)e(jm/p)\right|^2.
\end{equation}
For $p\nmid mm'$ the two forbidden classes agree just when
$m=m'\bmod p$. The covariance kernel before division by
$(p-1)^2$ is thus $p\ind_{m=m'\bmod p}-1$.
For uniform units the right side is an upper bound up to
an absolute constant. For this, center the entire sum in
\eqref{eq:inc} on the units and bound its variance by its
uncentered second moment there. This is at most $p/(p-1)$
times the uncentered second moment on all residues. The
square of the extra normalizing factor is bounded since
$p\ge3$.

The coefficient $F_p$ changes with the prime in
\eqref{eq:var}. A common coefficient is needed to apply
the large sieve. For the terminal coefficient defined above put
\[
       Z_p=\sum_{j=1}^{p-1}
         \left|\frac1N\sum_{\substack{m\in J\\p\nmid m}}
                       F_*(m)e(jm/p)\right|^2 .
\]
Then $F_p(m)=\E_*(F_*(m)\mid\cF_{p^-})$, so that
\begin{equation}\label{eq:terminal}
 V_p\ll P^{-2}\E_*(Z_p\mid\cF_{p^-}),\qquad
             \sum_{P<p\le P'}Z_p\ll S_P^2
\end{equation}
where the second assertion holds for every realization.
To prove it, first omit $p\nmid m$ in the definition of
$Z_p$. Lemma~\ref{lem:sparseLS} and \eqref{eq:terminalmass}
give the result. The removed multiples of $p$ contribute
$\ll S_P^2\sum_{P<p\le P'}1/p$ by the preceding estimate
on the zero class.

Condition now on $\cF_P$, so $S_P$ is fixed.
For any integer $j\ge1$ it follows that in this conditional
probability space
\begin{equation}\label{eq:variance}
       \left\|\sum_{P<p\le P'}V_p\right\|_{L^j}
                                \ll j S_P^2/P^2 .
\end{equation}
At $j=1$ take expectations. For $j>1$ test the sum against a
nonnegative variable $W$ of norm one in $L^{j/(j-1)}$.
By \eqref{eq:terminal}, the pairing is bounded by a constant
times
\[
  P^{-2}\E_*\left[
   \left(\max_{P<p\le P'}\E_*(W\mid\cF_{p^-})\right)
                  \sum_{P<p\le P'} Z_p\,\middle|\,\cF_P\right].
\]
The second bound of \eqref{eq:terminal} and Doob's maximal
inequality \cite{Williams} with constant $j$ give
\eqref{eq:variance}.

%% file: model.tex
\section{Returning to the shorter sieve}\label{sec:model}
\begin{proof}[Proof of Proposition~\ref{prop:change}]
Condition on $\cF_P$ for the whole block $P<p\le P'$.
Write $b_P=S_P/P$ and $S=\sum\Re X_p$ and $U=\sum V_p$.
All expectations in this paragraph are conditional on $\cF_P$.
From \eqref{eq:variance}, by summing the exponential series
and using $j!\ge(j/e)^j$, we get
$\E_*\exp(cU/b_P^2)\ll1$ for an absolute $c>0$.
On the other hand
\[
           \E_*\exp(\alpha S-C\alpha^2 U)\le1
                     \qquad (|\alpha|\le c_1/b_P)
\]
for a sufficiently small $c_1>0$. This follows by successive
conditioning using \eqref{eq:incbound}, zero conditional mean,
and $e^u\le1+u+C u^2$ for $|u|\le1$.
Cauchy--Schwarz with the two bounds, for both signs of $\alpha$,
gives $\E_*\exp(c_2|S|/b_P)\ll1$. The same proof applies to
the imaginary parts, giving
\[
             \left\|\sum_{P<p\le P'}X_p\right\|_{L^r}
                                  \ll r S_P/P .
\]
In the law of the units $S_P=1$. In the uniform law on all
residues we have $\|S_P\|_{L^r}\ll\log(2r)$. Indeed for
primes up to $r$ use the deterministic Mertens bound.
For primes $t>r$ the local factor in the moment is
$1+O(r/t^2)$ and the product is bounded. Taking expectations,
the block therefore costs $O(h(r)/P)$ in $L^r$.
Sum by Minkowski on blocks starting at $z$ and use
\eqref{eq:D}. Lemma~\ref{lem:transfer} now gives
\eqref{eq:short} since $r\le C_0\ell$ and $z\le L^B$.

For the maximum take $z^2\le2^m<2z^2$ equal cells in $J$.
Every grid prefix decomposes into at most one block on each
of $m+1$ dyadic levels. At level $k$ use \eqref{eq:short} on
each block of length $N/2^k\ge N/(2z^2)\ge w^5$. Returning
to the denominator $N$ and bounding the $r$-th power of
the maximum by the sum of the $r$-th powers gives a cost
$O(2^{-k(1-1/r)}h(r)/z)$, summable for $r\ge2$.
For a partial cell use the sum of both positive weights on
the entire cell. It is at most the absolute difference of
their sums there plus twice the sum of $\Lambda_z$ there.
The first part is handled by the same block estimate with
test one. The second, divided by $N$, is $O(\log(2z)/z^2)$.
Taking differences of prefixes proves \eqref{eq:max}.
\end{proof}

\begin{proof}[Proofs of Theorems~\ref{th:test} and \ref{th:uniform}
given Proposition~\ref{prop:arbitrary}]
For the fixed moments, take the next even order if necessary.
Use \eqref{eq:fixedw} and then Proposition~\ref{prop:change}
at $z=s$ or $2\le z\le L^{C_1}$, taking $C_1\ge1$
without loss and $B>C_1+2$. For $s<2$ we have $\Lambda_s=1$.
Bounded $s$ can be treated by
Lemma~\ref{lem:mom} with $N=Y$, applied also with the
shorter sieve weight. To see the required uniform bound
for $2\le z\le L^{C_1}$, in the proof of
Lemma~\ref{lem:sieve} simply replace $w$ by $z$. The
product on primes $z<p\le Q^c$ in the prime modulus case
costs $O(\log(2z)/L)$ even for bounded $z$. For $\mu$ and $\lambda$ no sieve is required.

For Theorem~\ref{th:uniform} we have \eqref{eq:simw} with
$t=s\ge V$. We may take the constants there for $\eps/2$.
The cells have $N\ge Y^{3/4}$ for $Q$ large. In \eqref{eq:max}
take $z=s$ and the same even order $r$ as for \eqref{eq:union}.
Since $h(r)\ll_{C_5} V$,
Markov's inequality and the same union give
\eqref{eq:simw} with $\Lambda_s$ in place of $\Lambda_w$.
An interval of length at least $Y e^{-DV}$ meets cells of
total length at most three times its length. This proves
the theorem.
\end{proof}

%% file: sharp.tex
\section{A test for an omitted prime}\label{sec:sharp}
\begin{proof}[Proof of Theorem~\ref{th:lower}
given Proposition~\ref{prop:arbitrary}]
Use Proposition~\ref{prop:arbitrary} with $D=1$,
$\delta<\min(1/10,\eps)$ and $C$ sufficiently large in terms
of $r,C_1$. Let $\cS$ be the complement of the resulting
$\cE$ in the interval of quotients and take $w=L^B$ with
$B>C_1+2$ sufficiently large. We may assume $C_1\ge1$ by
increasing it. On $\cS$ the proof of \eqref{eq:cellgood}
with the trivial bound $O(L)$ gives
\[
  \sup_{\operatorname{supp}(\xi)\subseteq\cS}
        \norm{U_q((Y,2Y];\xi,\Lambda-\Lambda_w)}_r
                                          \ll L^{-C_1-2}
\]
over the weights of modulus at most one.
Proposition~\ref{prop:change} with the next even order
gives the claimed upper bound.

For $2\le z\le L^{C_1}$ take a prime $p$ in
\[
          (\max(z,|b|,2),\,2\max(z,|b|,2)]
\]
and let $\chi$ be the Legendre symbol modulo $p$.
Take
\[
         \xi(m)=\chi(m)\ind_{m\in\cS},\qquad
         \gamma(q)=\chi(-bq).
\]
We test the normalized sum against $\gamma$ in each measure.
By the preceding bound we may replace $\Lambda$ by $\Lambda_w$.
It suffices by H\"older to show that the pairing of the
difference of the two models has modulus $\gg_b1/z$.

First take independent residues. The average with $\Lambda_z$
vanishes as the residue at $p$ is free.
For $\Lambda_w$, if $p\nmid m$, including the character
of $m$ the local mean at $p$ is
\[
    \E_*\left[\chi(-bqm)
       \frac p{p-1}\ind_{qm\ne-b\bmod p}\right]
      =
      \begin{cases}
           -1/(p-1) &\text{on all residues},\\
           -p/(p-1)^2 &\text{on the units}.
      \end{cases}
\]
Indeed the term removed has character $\chi(b^2)=1$.
If $p\mid m$ the weight is zero. All other local means
are nonnegative. Their product is bounded below by an
absolute positive constant when $(m,bp)=1$ and $m+b$
is odd. At two the condition allows the odd residue of
$q$, and at every other prime $t$ in this product the
mean is at least $1-1/(t-1)^2$. These restrictions leave
$\gg_b Y$ integers in $\cS$ by \eqref{eq:density}.

For completeness we justify the signed averages in the
two actual measures. At fixed $m$ fix the class of $q\bmod p$
before applying either sieve. For all integers the proof
of \eqref{eq:trunc} on the remaining primes gives the
independent mean with error $O(L^{-C_1-2})$ after summing
the classes with their weights.
For prime $q$ we need both bounds. Work in a unit class
modulo $p$. At each other prime $t$ used in the model
there is at most one forbidden unit class, or the test
vanishes identically. Use both Bonferroni bounds to orders
about $\ell^3$ for the positive count in the chosen class.
The densities differ by $O(\exp(-c\ell^3))$ since
$\sum_{t\le w}1/(t-1)\ll\log\log(3w)$.
Each nontrivial intersection gives a single reduced
class modulo $pd$, where $d$ is a squarefree product
of the other primes and
\[
                    pd\le \exp(O_B(\ell^4))=Q^{o(1)} .
\]
There is at most one $d$ for each modulus at fixed $p$.
Bombieri--Vinogradov as in Section~\ref{sec:counts} thus
gives the count with arbitrary logarithmic saving after
summing errors, even allowing $O(pL\log w)$ for the
classes and weights before division by $Q$. This gives
the independent unit mean times $L(\pi(2Q)-\pi(Q))/Q\sim1$,
with additive error $O(L^{-C_1-2})$. The two lower bounds
follow. To obtain the assertion for unrestricted support
combine with Theorem~\ref{th:test}, taking $\eps<\delta$
in its estimate.
\end{proof}

We now turn to the remaining analytic estimate.
None of the changes of sieve in Sections~\ref{sec:transfer}--%
\ref{sec:sharp} will be needed in its proof.

%% file: typical.tex
\section{Which factors to distinguish}\label{sec:typical}
In the proof of Proposition~\ref{prop:arbitrary} we change
notation to allow two copies of the quotient. Write $-\nu$
for the fixed residue previously denoted by $b$.
The large modulus will be $h$, the two quotients $a,b$
and the integer to which $g$ is applied will be $ah-\nu$.
Put $x=QY$. We keep $L=\log Q$, $\ell=\log L$ and $s$ as
in \eqref{eq:size}, and have $\log x\sim L$ in the sense of
asymptotic equivalence. Suppose $s\to\infty$.

\subsect{Parameters}
Choose fixed constants
\[
  \theta<\vartheta<1/2,\qquad
  0<\kappa<\min(\vartheta,1/6,(1-2\vartheta)/3),\qquad
  0<\eta_0<\min(\delta/10,\kappa/4)
\]
where $\delta$ is the exponent loss in \eqref{eq:density}.
Use
\begin{equation}\label{eq:thresholds}
 f=L^{s^{\eta_0}},\qquad T=L^{s^{2\eta_0}},\qquad
 F=\exp(L^\vartheta),\qquad Z=\exp(L^{1-\kappa}).
\end{equation}
Thus $T=Y^{o(1)}$, $2Y<F$ for large $Q$, and $f$ exceeds
every fixed power of $L$. In particular $f<T$. Let
\begin{equation}\label{eq:B0}
 B_0=\lceil C_1\log s\rceil,\qquad
 b_0=\lceil C_2\log s/\log\log s\rceil,\qquad
 K=\lceil10 b_0/\kappa\rceil
\end{equation}
with $C_1,C_2$ sufficiently large.

Factor $a\sim Y$ as $lA$, where $l$ is its part supported
on primes $\le f$ with their full multiplicities. Call $a$
admissible if
\begin{enumerate}
\item $l\le T$, $\tau_2(l)\le L^6$,
\item $A$ is squarefree with $K\le\omega(A)\le B_0$,
\item for each $p\mid A$,
\begin{equation}\label{eq:near}
    \#\{r\mid A:r\text{ prime},\
                      p^{1/(100 B_0)}\le r\le p\}\le b_0 .
\end{equation}
\end{enumerate}
Only the prime factors of $A$ are subject to
\eqref{eq:near}. We distinguish the $K$ smallest of them.
All the prime factors of $a$ are still used in the test.

Why not just distinguish one factor in each of $K$ prescribed
bands? In a sum over $a=dv$ with the weight $\xi(dv)$
we cannot rely on cancellation after fixing $v$ and
summing estimates over $v$. We retain $v$ in a list
at a vertex. There will be one omission from that list
for each possible way of choosing the distinguished
factors. The count in \eqref{eq:near} will limit how
many large primes we have to specify when a walk
reaches previously encountered primes. It allows their
sizes to be interlaced.

\begin{lem}\label{lem:admissible}
The set of nonadmissible $a$ satisfies \eqref{eq:density}
with $t=s$.
\end{lem}

\begin{proof}
Work in an interval of length $N\ge Y L^{-D}=Y^{1-o(1)}$
in $(Y,2Y]$. The prime squares above $f$ cost $O(N/f)$ by
counting multiples up to $p\le\sqrt{2Y}$. Also
$\sum\tau_2(a)\ll N\log Y$ by counting divisors up to
$\sqrt{2Y}$ twice. This deals with the second condition on $l$.

For $l>T$ choose a fixed integer $k$ with $k\eta_0>3$.
We may discard the $a$ divisible by a prime power
$p^j>Y^{1/(2k)}$ with $p\le f$. Their proportion is
$O(f\log Y(Y^{-1/(2k)}+1/N))$. Otherwise, in expanding
\[
               (\log l)^k=\left(\sum_{p\le f,\ p^j\mid a,\ j\ge1}
                                      \log p\right)^k
\]
we can restrict the powers to $p^j\le Y^{1/(2k)}$.
Each least common multiple is then at most $\sqrt Y$, so
the moment is at most twice that in the independent model
with geometric exponents of tails $p^{-j}$. Its $k$-th
moment is $O_k((\log f)^k)$, since the exponential moment at
$1/\log f$ is
$\prod_{p\le f}(1-1/p)/(1-p^{-1+1/\log f})\ll1$
by $\sum_{p\le f}(\log p)/p\ll\log f$.
The proportion with $l>T$ is therefore $O(s^{-3})$.

For any family of primes of reciprocal sum $v$, the proportion
of integers with at least $2j$ distinct prime factors from
that family is $O(v^j/j!)$ here. The $j$ smallest have product
at most $\sqrt{2Y}$, so for each product the density is at
most twice its reciprocal. For all primes in $(f,2Y]$ we have
$v\le\log s+O(1)$. This deals with $\omega(A)>B_0$. To
test \eqref{eq:near}, cover the possible $\log p$ by
$O(\log s)$ dyadic intervals $(u,2u]$. All relevant $\log r$
lie in $[u/(100 B_0),2u]$, giving $v=O(\log(2B_0))$ by
Mertens' theorem. In both tests the stated proportions are
$O(s^{-3})$ for $C_1,C_2$ sufficiently large, by Stirling's
formula.

Finally count the distinct factors in $(f,L^{s^{1-\eta_0}}]$,
calling the count $j(a)$. The prime reciprocal sum is
$(1-2\eta_0)\log s+o(1)$. Majorize
$\ind_{j(a)<K}$ by $\eta_0^{-K}\eta_0^{j(a)}$.
Expand the latter power as the product of
$1-(1-\eta_0)\ind_{p\mid a}$ and apply Bonferroni at an
even order $O(\log s)$, with a large enough constant.
As in Section~\ref{sec:inputs}, the counting errors total
$Y^{o(1)}$ and the tail in density is $O(s^{-3})$. The
upper bound is
\[
    \ll \eta_0^{-K}
         \left(s^{-(1-\eta_0)(1-2\eta_0)+o(1)}+s^{-3}\right)
                 \ll s^{-1+\delta},
\]
since $K=o(\log s)$. This proves the lemma.
\end{proof}

%% file: typeone.tex
\section{Reduction to a sum with two long factors}\label{sec:typeone}
Take
\begin{equation}\label{eq:Phi}
   \Phi(t)=\sum_{ah=t}\xi(a)\gamma(h),\qquad
   |\xi|,|\gamma|\le1,\quad \xi\ \text{supported on admissible } a .
\end{equation}
We incorporate the interval $I$ in $\xi$ and $h\sim Q$ in
$\gamma$. In estimates for \eqref{eq:Phi} we allow further
restrictions on either coefficient. Put
\[
  U=x^{1/5},\quad E=x^{1/100},\quad
  R_Z(d)=\ind_{\lowp(d)>Z},
\]
using $\lowp(1)=\infty$ and $\topr(1)=1$ for the least and
greatest prime factor conventions.
For $m=m_0 d$ with $\topr(m_0)\le Z$ and $R_Z(d)=1$ the
decomposition is unique.

\begin{prop}\label{prop:typeII}
Let $MN\asymp x$ and $M,N\ge x^{1/6}$.
On a subinterval of $(M,2M]$ take
\begin{equation}\label{eq:alpha}
     \alpha_m=m^{i\tau}g_0(m_0)\mu(d)\ind_{d>U},
          \qquad |g_0|\le1,\quad |\tau|\le x,
\end{equation}
and zero elsewhere. Let $\beta_k$ be supported on
$k\sim N$ with $R_Z(k)=1$, and $|\beta_k|\le L^{C_3}$.
For every fixed $D_*>0$ one has
\begin{equation}\label{eq:typeII}
           \sum_{m,k}\alpha_m\beta_k\Phi(mk+\nu)
                         \ll_{D_*,C_3} x L^{-D_*}.
\end{equation}
\end{prop}

We will prove this extension of \cite[Theorem 28]{Hughes}
in Sections~\ref{sec:reduction}--\ref{sec:arcs}. In the
present section we deduce \eqref{eq:good} from it.
We follow \cite[Section 3]{Hughes}, spelling out the
dependence on the unrestricted small factors in $a$.

\subsect{The terms with one divisor}
Let $\cI$ be an interval in $[1,10x]$. We have
$|\Phi|\le\tau_2$, $\sum_{t\le10x}|\Phi(t)|\ll x$ and
\begin{equation}\label{eq:typeIeasy}
  \sum_{\substack{t\le10x\\t=\nu\bmod y}}|\Phi(t)|
     \le |\nu|\sum_{a\sim Y}\left(\frac{10x}{a y}+1\right)
                    \ll_\nu x/y\qquad(y\le x^{0.42}).
\end{equation}
If $ah=\nu\bmod y$ is soluble, then $(a,y)\mid\nu$ and
there are $(a,y)$ possible classes for $h$. This replaces
the coprimality of the selected primes in that calculation.

Write $S(\chi)=\sum_{t\in\cI}\Phi(t)\chi(t)$.
As in \cite[Lemma 21]{Hughes}, for $D_1\ge1$ we have
\begin{equation}\label{eq:largeb}
 \sum_{y\le x^{0.42}}\frac1{\vp(y)}
       \sum_{\substack{\chi\bmod y\\ {\rm cond}(\chi)\sim D_1}}
           |S(\chi)|\ll x L^3(D_1^{-1}+f^{-1/2}) .
\end{equation}
Indeed, remove the imprimitive part $y'$ of the modulus
by putting $\ind_{(ah,y')=1}$ into the two coefficients.
Use the Perron separation as in Section~\ref{sec:inputs}.
For fixed $y'$ and frequency, Cauchy and the multiplicative
large sieve for primitive characters give
\[
    \ll \frac1{D_1}\big((D_1^2+Y)Y(D_1^2+x/Y)(x/Y)\big)^{1/2}
\]
apart from $1/\vp(y')$. Now $f\le Y=x^{o(1)}$,
$D_1\le x^{0.42}$ in a nonempty sum and the integral and
sum on $y'$ cost $O(L^2)$.

Consequently, if $|W_y|\le L^{C_4}\tau_{C_4}(y)$ for fixed
integral $C_4$, supported on $y\le x^{0.42}$ coprime to $\nu$,
and $1\le R_0\le f^{1/10}$, then
\begin{align}
 \sum_y W_y\sum_{\substack{t\in\cI\\t=\nu\bmod y}}\Phi(t)
 &=\sum_{r\le R_0}\sum_{\chi\bmod r}^{*}\overline{\chi(\nu)}
          \sum_{t\in\cI}\Phi(t)\chi(t) V_r(t)
       +O(x L^{C_5} R_0^{-1/3}),                                   \label{eq:typeI}\\
 V_r(t)&=\sum_{\substack{r\mid y\\(y,t)=1}}\frac{W_y}{\vp(y)},\nonumber
\end{align}
where the star denotes primitive characters and
$C_5$ depends only on $C_4$. This is the proof of
\cite[Lemma 22]{Hughes}. For clarity, a conductor block
$(D_1,2D_1]$ in the character expansion without $W_y$
costs at most $O(xD_1\tau_2(y)/\vp(y))$ individually.
Use this bound with $\tau_{C_4}^3$ on one third of the
absolute sum and \eqref{eq:largeb} on two thirds, by
H\"older. It gives $O(x L^{C_5}D_1^{-1/3})$ up to
$f^{1/10}$. Treat the whole tail beyond that point as
one block. By \eqref{eq:typeIeasy} and subtraction of
the small conductors its individual bound is the same
with $D_1=f^{1/10}$. The sum of \eqref{eq:largeb} over
the remaining blocks costs $O(x L^4 f^{-1/10})$.
This proves \eqref{eq:typeI}.

For the surviving terms we need, uniformly in $t\le10x$,
\begin{align}
  D(t)&=\sum_{\substack{d\le U\\(d,t)=1}}
           \frac{\mu(d)R_Z(d)}{\vp(d)}\ll \exp(-c L^\kappa),\nonumber\\
  E(t)&=-\sum_{\substack{d\le U\\(d,t)=1}}
        \frac{\mu(d)R_Z(d)\log d}{\vp(d)}
          =c_Z(1+O(L/Z))+O(\exp(-c L^\kappa)),                      \label{eq:DE}\\
  c_z&=\prod_{p\le z}p/(p-1).\nonumber
\end{align}
This is \cite[Lemma 23]{Hughes}. In its proof the Euler
factors with $p\le Z$ or $p\mid t$ come from removing
$1/\zeta(1+s')$ from the Dirichlet series in the auxiliary
variable $s'$. The tail estimate uses
$\log U/\log Z\gg L^\kappa$ and there are $O(L)$ prime
factors of $t$ above $Z$. These bounds still hold with
$L=\log Q$ and $t\le10x$.
\subsect{Two truncations}
We wish to estimate $\sum_n g(n)\Phi(n+\nu)$.
The original supports restrict $n$ to $[x/2,5x]$.
For any fixed $A>0$ the loss $O_A(xL^{-A})$ is admissible.
We may discard $n$ with $Z$-smooth part above $E$, or
with a squared prime factor above $Z$. Their numbers are
$O(x\exp(-c L^\kappa))$ and $O(x/Z)$, by Rankin's trick
at $1/\log Z$ and summing over squares. In particular
in expansions of $R_Z(k)$ for $k\mid n$ we may truncate
\[
          \sum_{\substack{e\mid k\\ \topr(e)\le Z}}\mu(e)
\]
at $e\le E$. The same holds for $w\le Z$ and for a subset
of the sieving primes. All weights involving divisors lost
or added on these exceptional sets are harmless by Cauchy
and the usual estimates
$\sum_{n\le10x}\tau_j(n)^k\ll_{j,k} x L^{j^k-1}$
for fixed $j,k$. The extra factor $\Phi(n+\nu)$ is
bounded by $\tau_2(n+\nu)$, so H\"older treats it
separately.

For bilinear terms with $m,k>U$ we may truncate a
coefficient bounded by $\tau_2(k)$ to
$\tau_2(k)\le L^{C_3}$ at a cost $O_A(xL^{-A})$ by
these same estimates, increasing $C_3$ as needed.
In the applications here $h\sim Q$ is already in
$\gamma$ and $a\sim Y$ in $\xi$. There is no additional
cutoff on $mk$. Thus we can split $m,k$ dyadically at
a cost $O(L^2)$ and apply Proposition~\ref{prop:typeII}
with $M,N\ge U/2$ and $\tau=0$.

\subsect{The bounded functions}
For either $\mu$ or $\lambda$ write $n=m_0 r$ with
$\topr(m_0)\le Z$, $R_Z(r)=1$. On the retained set
$g(n)=g(m_0)\mu(r)$ and $r>U$. Put
$\mu_U=\mu\ind_{[1,U]}$, $e_U=\ind_{\{1\}}-\mu_U*1$,
where $*$ denotes Dirichlet convolution and $1$ the
constant function. The identity
\[
   \mu R_Z=2\mu_U R_Z-(\mu_U R_Z)*(\mu_U R_Z)*R_Z
                       +((\mu-\mu_U)R_Z)*(e_U R_Z)
\]
follows by expansion. The first term at $r$ vanishes.
The last term, with $m=m_0d$, $d>U$ and $e_U(k)=0$
for $k\le U$, is of type \eqref{eq:typeII}. We restore
all $r$ here using the truncation bounds.

For the remaining term the divisor is
$y=m_0 d_1 d_2 e\le x^{0.42}$,
with $d_1,d_2\le U$, $R_Z(d_1d_2)=1$, $m_0,e\le E$
and $\topr(m_0e)\le Z$. Its weight sums
$g(m_0)\mu(d_1)\mu(d_2)\mu(e)$ over these factorizations.
The condition is $t=n+\nu=\nu\bmod y$.
Write $y=y_0y_1$ with $y_0$ supported on primes dividing
$\nu$ and $(y_1,\nu)=1$. Discard $y_0>L^{C_6}$ at cost
$\ll xL^4 L^{-C_6/2}$ by \eqref{eq:typeIeasy} and
$\sum_{y_0\mid\nu^\infty}\tau_4(y_0)/\sqrt{y_0}\ll_\nu1$.
For the remaining $y_0$ fix both $a,h\bmod y_0$. This
takes at most $y_0^2$ choices and keeps \eqref{eq:Phi}
even when $a$ is not a unit. Apply \eqref{eq:typeI} to
$y_1$ with $R_0$ a sufficiently large power of $L$
after $C_6$ is chosen. Then $r\le R_0<Z$ divides the
smooth part of $y_1$. The sum on $d_1,d_2$ in $V_r(t)$
therefore gives
\[
                    D(t)^2+O(L^2/Z).
\]
Indeed the discrepancy from multiplying the two denominators
is confined to a common prime $p>Z$ and is bounded on summing
$\ll L^2\sum_{p>Z}p^{-2}$, by $1/\vp(uv)\le
1/(\vp(u)\vp(v))$. The other two variables have total
absolute weight with their denominators at most
$y_0 L^{O(1)}$, using
$1/\vp((m_0e)/y_0)\le y_0/\vp(m_0e)$ when $y_0\mid m_0e$.
Thus \eqref{eq:DE} gives the required saving after all
the logarithmic costs.

\subsect{The prime weight}
Put $r_0=\rad(2|\nu|)$. Restrict throughout to $(n,r_0)=1$
and split $a,h\bmod r_0$ accordingly. For the prime weight
the omission costs $x^{o(1)}$, and $\Lambda_w$ vanishes
on this omitted set. Vaughan's identity on $n>U$ gives
\[
  \Lambda(n)=(\mu_U*\log)(n)
     -(\mu_U*\Lambda_{\le U}*1)(n)
     +((\mu-\mu_U)*(\Lambda_{>U}*1))(n).
\]
We may multiply by $R_Z(n)$, since the total cost of
discarding powers of primes $\le Z$ is $x^{o(1)}$.
The last convolution is covered by \eqref{eq:typeII}
with the other coefficient bounded by $\log k$.
For the first two, expand $R_Z$ on the free factor
using $e\le E$ coprime to $r_0$. The divisors are
$de$ and $d e j$, where $d,j\le U$ are $Z$-rough.
Write $\log(n/d)=\log n-\log d$ and
$\log n=\log a+\log h+O_\nu(1/x)$, retaining the form
\eqref{eq:Phi} after dividing the new weights by $O(L)$.
The second term and the part from $\log n$ are negligible
by \eqref{eq:typeI} and \eqref{eq:DE}, choosing a sufficiently
large logarithmic power $R_0$. For the second term we again
separate the two rough variables, at cost $O(L^3/Z)$ for
the common primes. The remaining sum over $j$ with
$\Lambda(j)/\vp(j)$ is $O(L^2)$.

For the part from $-\log d$, the factor $V_r(t)$ in
\eqref{eq:typeI} is
\[
  E(t)\sum_{\substack{e\le E,\ \topr(e)\le Z\\
                         r\mid e,\ (e,r_0t)=1}}
                                      \frac{\mu(e)}{\vp(e)} .
\]
Extending the sum and applying \eqref{eq:DE} gives
\begin{equation}\label{eq:Vr}
         c_Z\frac{\mu(r)}{\vp(r)}\ind_{(r,r_0t)=1}
             \prod_{\substack{p\le Z\\p\nmid r r_0 t}}
                         \left(1-\frac1{p-1}\right)
              +O(\exp(-cL^\kappa)).
\end{equation}
The tail follows by Rankin at $1/\log Z$ with the
absolute coefficients. For $\Lambda_w$ use \eqref{eq:typeI}
with the divisors from the expansion at $w$. We obtain
\eqref{eq:Vr} with $Z$ replaced by $w$, as $R_0<w$.
For a nonzero main term the quotient of the expressions
at $Z$ and $w$ is
\[
            1+O\left(w^{-1}
                      +\sum_{\substack{p\mid t\\p>w}}1/p\right)
\]
by multiplying the factors for $p>w$ and taking $B>2$.
The mean of the sum in the error against $|\Phi(t)|$ is
bounded using
\[
 \sum_{t\le10x}\tau_2(t)\sum_{p\mid t,\ p>w}1/p
                  \ll x L/w ,
\]
since $\tau_2(pu)\le2\tau_2(u)$. This suffices even
with the factor $c_w=O_B(\ell)$, on choosing $B$ large
after the power of $L$ in $R_0$. This proves
\eqref{eq:good} subject to Proposition~\ref{prop:typeII}.
Together with Lemma~\ref{lem:admissible} it gives the
required reduction.

%% file: reduction.tex
\section{A comparison of two determinants}\label{sec:reduction}
We retain the notation of Proposition~\ref{prop:typeII}.
Use Cauchy in $h$ to bound the square of the left side of
\eqref{eq:typeII} by $O((x/Y)\mathcal Q)$, where
\begin{equation}\label{eq:square}
 \cQ=\sum_{h\ge1}\left|\sum_a\xi(a)
                      \sum_{mk=ah-\nu}\alpha_m\beta_k\right|^2 .
\end{equation}
In the expansion the two copies satisfy
\[
            \frac{mk+\nu}{a}=\frac{m'k'+\nu}{b}\in\mathbb N,
           \qquad t=bmk-am'k'=\nu(a-b).
\]
The determinant equation alone would allow a nonintegral
common value when $a$ and $b$ have a common factor.

As in Section~\ref{sec:typical} let $a=lA$, $b=uB$ with
$l,u$ supported on primes up to $f$. Write
\[
        i=(l,u^\infty),\qquad j=(u,l^\infty)
\]
for the parts on the common primes, retaining full
multiplicities in $l$ and $u$ respectively. For instance
$l=12,u=18$ give $i=12,j=18$, though $(l,u)=6$.
Choose $G=L^{D_0}$ and $P=L^{A_0}$ and put
\[
  \mathcal L(a,b;m,k,m',k')=
      \ind_{i,j\le G}\ind_{i\mid mk+\nu}\ind_{j\mid m'k'+\nu}.
\]
On $\R/\Z$ let $\|\cdot\|$ denote distance to the nearest
integer and take the arcs
\begin{equation}\label{eq:arcs}
 \fM_1=\bigcup_{d\le P}\ \bigcup_{r\bmod d}^{*}
                 \{\alpha:\|\alpha-r/d\|\le2P/Y\},\qquad
 \fM_\nu=\{\alpha:-\nu\alpha\in\fM_1\}.
\end{equation}
The star takes one representative of each reduced
residue class, including the single class for $d=1$.
The denominator $d$ here is auxiliary. Neither $a$ nor
$b$ is required to be coprime to it.
Take a real smooth function $\psi$ of compact support
equal to one on $[-4,4]$. Set
\[
    H_\nu(t;a,b)=\psi(-t/(\nu Y))
              \int_{\fM_\nu}e(\alpha(t-\nu(a-b)))\dd\alpha .
\]

\begin{prop}\label{prop:det}
Given $A_*>0$, choose $D_0$ sufficiently large and then
$A_0$ sufficiently large. With all indices in their original
ranges, one has
\begin{align}
  \mathcal Q&=\mathcal Q_{\rm maj}+O(xY L^{-A_*}),\label{eq:det}\\
  \mathcal Q_{\rm maj}
  &=\sum_{a,b}\xi(a)\overline{\xi(b)}
    \sum_{m,k,m',k'}\alpha_m\beta_k
     \overline{\alpha_{m'}\beta_{k'}}\,
       \mathcal L(a,b;m,k,m',k')H_\nu(t;a,b).\nonumber
\end{align}
For this comparison it is enough that
$|\alpha_m|,|\beta_k|\le L^{C_3}$ and $\beta_k$ be supported
on $Z$-rough integers.
\end{prop}

The condition \eqref{eq:alpha} will enter only in bounding
$\mathcal Q_{\rm maj}$. We first reduce the comparison to
pairs with disjoint prime factors above $f$.

\subsect{Cost per pair}
For each $a\sim Y$,
\begin{equation}\label{eq:div2}
       \sum_{h\ll x/Y,\ ah>\nu}\tau_2(ah-\nu)^2
                            \ll_\nu (x/Y)L^3 .
\end{equation}
Use $\tau_2^2\le\tau_4$ and remove a largest factor in each
ordered factorization into four factors. The product $d$
of the other three is $O(x^{3/4})$, and $d\mid ah-\nu$
allows at most $|\nu|$ classes of $h$ modulo $d$.
Summing $O_\nu(\tau_3(d)(x/(Yd)+1))$ proves \eqref{eq:div2}.
Thus by Cauchy each pair in \eqref{eq:square} costs
$O_\nu((x/Y)L^{4C_3+3})$.
There are $O(Y^2 G^{-1/2})$ pairs with $i>G$ or $j>G$.
Indeed $i=d$ requires $d\mid a$ and $\rad(d)\mid b$,
and
\[
             \sum_{d>G}\frac1{d\rad(d)}
                \ll G^{-1/2}
\]
by convergence of $\sum_d d^{-1/2}/\rad(d)$.
This fixes $D_0$ independently of $A_0$. We never restore
these pairs on the right of \eqref{eq:det}.

For each pair the major term has the same absolute bound
with an extra $O(P^3)$, since $|H_\nu|\ll P^3/Y$ and
$|t|\ll_\nu Y$ allows $O_\nu(1)$ values of $m'k'$ for
each $mk$, and conversely. Use $\sum_{n\ll x}\tau_2(n)^2
\ll xL^3$. There are $O(Y^2/f)$ pairs with $(A,B)>1$.
We may omit them on both sides at a negligible cost for
any fixed $A_0$.

For the remaining pairs, $t=\nu(a-b)$ with $\mathcal L=1$
is equivalent to equality of the integer quotients. The
prime powers supported on only one side divide the
corresponding numerator by the determinant equation, and
the others are dealt with by $\mathcal L$.
For $t=0$ in the comparison let $d=(a,b)\le G$. Then
$mk=(a/d)v$, $m'k'=(b/d)v$ with $v\ll xG/Y$. Using
$\tau_2((a/d)v)\le\tau_2(a)\tau_2(v)$ and summing gives cost
$O(x G P^3 L^{4C_3+5})$ altogether. Equality cannot have
$t=0$ since $a=b$ is excluded. We can therefore work with
$0<|t|\ll_\nu Y$ when comparing the two terms.

\subsect{The two operations}
To prove Proposition~\ref{prop:det}, we add the same
product $D$ of auxiliary primes above $f$ to the two
labels. The positions will be
\begin{equation}\label{eq:positions}
            (Dbm,k'),\qquad (Dam',k).
\end{equation}
Their determinant divided by $D$ is $t$.
In the model for the resulting graph the determinant is
divided by $-\nu$ as well, so the exact equation becomes
$\det(z,z')/D=b-a$. At primes above $f$ we average
projective lines. At primes up to $f$ we fix a matrix
of determinant one throughout the norm estimate.
The next section explains the gain from the resulting
congruences on the positions and the labels.

%% file: rational.tex
\section{The multiplicity of the rational frequencies}\label{sec:rational}
This section is independent of the walk argument. Set
$\freq=(\R/\Z)\setminus\fM_1$ and define
\begin{equation}\label{eq:kernel}
 \cK(t,d)=\psi(t/Y)\int_{\freq}e(\alpha(t-d))\dd\alpha .
\end{equation}
At integral arguments it splits as
$\psi(t/Y)\ind_{t=d}$ minus the corresponding major integral.

\begin{lem}\label{lem:freq}
Let $\cB=[-A_1,A_1]\times[-A_2,A_2]$ with
$A_1 A_2\asymp Y$, $\min A_i\gg Y^{1/10}$.
For $l\le T$ with $\tau_2(l)\le H=L^6$ take points
$z'\in\Z^2\cap\cB$ satisfying a linear congruence
$r_l(z')=0\bmod l$ with the gcd of both coefficients
and $l$ bounded by $C$. Similarly take $u,z$ for the rows,
allowing different linear forms. For any numbers
$|c_{ul}|\le1$ vanishing unless $(u,l)\le G$, the matrix
on these points with extra integer indices $n,m$,
\begin{equation}\label{eq:lowmatrix}
    (u,z,n\,;\,l,z',m)\longmapsto
     c_{ul}\frac{\sqrt{ul}}Y\cK(\det(z,z'),un-lm),
\end{equation}
has $\ell^2$ operator norm
\[
  \ll_{\psi,C}
       H\sqrt G\log(2T)P^{-1/3}+Y^{-1/1000}.
\]
\end{lem}

Applying a bound separately for each pair of small parts
would cost a power of $T$, which can exceed any fixed power
of $L$. We keep both effects of divisibility in
\eqref{eq:lowmatrix}. One restricts positions. The other
reduces the denominators at which a given label is tested.

\begin{proof}
Use finitely supported vectors. Insert Fourier inversion
for $\psi$, fix the real frequency $w$ in that integral,
and write $\beta=\alpha+w/Y$. The determinant matrix has
entries $e(\beta\det(z,z'))$. Let $F_l(\eta)$ and
$G_u(\eta)$ be the two Fourier transforms in $m,n$ with
positive sign, as vectors in the positions. They occur at
$l\alpha,u\alpha$ respectively. Write $\|F\|_2,\|G\|_2$
for the norms on summing their squared norms over indices
and integrating in $\eta$ on the circle. Plancherel gives
the original norms and replacing $\eta$ by $l\alpha$ or
$u\alpha$ preserves the integrated bounds.

Put $K_1=Y^{1/100}$. Outside the intervals
\begin{equation}\label{eq:auxfreq}
  \beta=j/q+\epsilon,\qquad (j,q)=1,\quad
          q\le K_1,\quad |\epsilon|\le 2K_1/Y
\end{equation}
the unrestricted determinant matrix has norm
$\ll Y\log(2Y)(K_1^{-1}+Y^{-1/10})$ by the calculation in
\cite[Lemma 26]{Hughes}. Indeed a Dirichlet approximant
with denominator $\le\lceil Y/K_1\rceil$ has denominator
$>K_1$. The matrix factors into the two rectangular
exponential matrices with sides $\asymp A_1,A_2$,
one a conjugate transpose of the other. The usual
geometric sum bound on either Gram matrix gives
$\ll(Y/q+A_1+A_2+q)\log(2Y)$ for its norm.
After normalizing we may sum separately on $l,u$,
using Plancherel and $T=Y^{o(1)}$. This costs
$O(Y^{-1/100+o(1)}\|F\|_2\|G\|_2)$.

On \eqref{eq:auxfreq} let $d=(q,l)$ and $d'=(q,u)$.
We claim that the determinant matrix restricted to
the indicated points has norm at most
\begin{equation}\label{eq:fibres}
   \ll_C \frac{Y}{\sqrt{ul}}\frac{\sqrt{d d'}}q
                    \frac1{1+Y|\epsilon|}+Y^{1-1/20}.
\end{equation}
Put $v=\lcm(q,l,u)$ and write $z=v k+r$, $z'=v k'+r'$
using representatives in $[0,v)^2$. Enlarge the boxes to
complete blocks with sides $O(A_i/v)$ in $k,k'$, extending
by zero. In the $\epsilon$-phase we can replace the
determinant by $v^2\det(k,k')$ at an entrywise cost
$O(K_1v/\min A_i)=O(Y^{-0.08+o(1)})$.
The resulting norm error fits in \eqref{eq:fibres}.

The remaining matrix is a tensor product. Modulo $q$ the
determinant matrix has norm $q$ by orthogonality. Each
residue lifts to at most $C(v/q)^2d'/u$ permitted values
of $r$. Indeed on the lift the linear congruence has
coefficients multiplied by $q$, with common gcd with $u$
at most $C d'$. For $r'$ the bound uses $d/l$. Lifting
costs the square root of each multiplicity.

In the other factor rescale to $(v k_i/A_i)_{i=1,2}$.
On a fixed bounded set the continuous kernel
$e(\epsilon A_1 A_2\det(y,y'))$ has norm
$\ll(1+Y|\epsilon|)^{-1}$ by the trivial estimate and
two-dimensional Plancherel. Making it constant on each
pair of cells with the discrete values changes its uniform
norm by $O(K_1v/\min A_i)\ll K_1^{-1}$. On functions
constant on each cell the matrix is multiplied by the cell
area $v^2/(A_1A_2)$. The discrete norm is thus
$\ll(Y/v^2)(1+Y|\epsilon|)^{-1}$. Multiplication proves
\eqref{eq:fibres}. Its error may again be summed over all
$l,u$ by Plancherel, with no factor for the number of arcs.
For $t\le K_1$ define
\[
  U_{l,t}^2=\sum_{i\bmod t}^{*}
    \int_{\|\eta-i/t+lw/Y\|\le 2K_1l/Y}\|F_l(\eta)\|^2\dd\eta
\]
and similarly $V_{u,t}^2$. At fixed $l$ all these intervals
are disjoint since $K_1^3T=o(Y)$. Thus
$\sum U_{l,t}^2\le\|F\|_2^2$, and likewise for $G$.
For given $q$ the reduced frequencies $lj/q$ have
denominator $q/d$, with multiplicity at most $d$. Hence
\[
 \sum_{j\bmod q}^{*}
   \int_{\|\beta-j/q\|\le2K_1/Y}\|F_l(l\alpha)\|^2\dd\alpha
                  \le(d/l)U_{l,q/d}^2.
\]
There is a corresponding factor $d'/u$ on the other side.
If $|w|\le P/2$ and $\alpha\in\freq$ then $Y|\epsilon|\ge P$
for $q\le P$. Let $\rho_q=P^{-1}$ in this case
($|w|\le P/2$, $q\le P$), and $\rho_q=1$ otherwise.
Cauchy in $j,\epsilon$ now bounds the main contribution of
$l,u,q$ by
\[
   \ll \rho_q\frac{d d'}{q\sqrt{lu}}\,
                 U_{l,q/d} V_{u,q/d'} .
\]
In a nonempty sum $dd'\le Gq$, since $(d,d')\mid(l,u)$.
Use Cauchy over $l$ with $(l,q)=d$ and similarly over $u$.
Since $\sum_{l\le T,\,d\mid l}1/l\ll\log(2T)/d$, the result is
\[
  \ll \rho_q\log(2T)\sqrt{G/q}
       \left(\sum_{l:(l,q)=d} U_{l,q/d}^2\right)^{1/2}
       \left(\sum_{u:(u,q)=d'} V_{u,q/d'}^2\right)^{1/2}.
\]
Finally sum by Cauchy over $q\asymp Q_1,d,d'$. A cell
$(l,t)$ in the first square can occur only for $q=td$,
$d\mid l$, $d'\mid q$. Its multiplicity is
$\ll H Q_1^{1/6}$ by the elementary divisor bound,
as is that of a cell in the second square. Thus the
cost is
\[
 \ll H\sqrt G\log(2T)\,Q_1^{-1/3}\max_{q\asymp Q_1}\rho_q
                  \|F\|_2\|G\|_2 .
\]
Sum in dyadic ranges split also at $P$ and integrate
against $|\widehat\psi(w)|$. Its rapid decay on $|w|>P/2$
gives the claimed estimate.
\end{proof}

%% file: positions.tex
\section{Lists of primes and a set of positions}\label{sec:positions}
We now construct the finite model. We use the geometry and
the projective lines of \cite[Sections 4--8]{Hughes}.
There will be just one pool of large primes. A list also
specifies the part of the quotient that stays outside the
pool and the large primes that are not distinguished.

\subsect{Lists and omissions}
Let $\cP_>=\{p:f<p\le F\}$ and put
\begin{gather}
  J=\lfloor L^\kappa\rfloor,\quad R=\lceil L^{\vt+2\kappa}\rceil,
  \quad \cV=\sum_{p\in\cP_>}1/p\asymp\ell,\nonumber\\
  W=\binom{J+K}{K},\qquad C_*^2=(J+K)!/\cV^{J+K}.
                                                               \label{eq:JW}
\end{gather}
Here Mertens' estimate for $\cV$ uses
$\log\log f=\log\ell+\eta_0\log s\le
\eta_0\theta\ell+O(\log\ell)$.
We will use the estimates
\begin{gather}
 \log W\ge (10-o(1))b_0\ell,\qquad
       |\log(K!/\cV^K)|=o(\ell),                               \label{eq:margin}\\
 B_0\ell=o(\log f),\qquad
 \log T+B_0\ell=o((\log Y)/B_0),\qquad
 R(J+B_0)L^\vt=o(L).                                           \label{eq:margin2}
\end{gather}
For the first two use $K\ll\ell/\log\ell$, Stirling and
$\log J\sim\kappa\ell$. For the others use
$\log Y=s\ell$, $\log T=s^{2\eta_0}\ell$ and
$2\vt+3\kappa<1$.

A list $\cG$ consists of
\begin{itemize}
\item an unordered set of $J+K$ primes in $\cP_>$,
\item a squarefree integer $e_0\le 2Y$ with at most
$B_0-K$ other primes of $\cP_>$ and no other factors,
\item an integer $u\le T$ supported on primes up to $f$,
with $\tau_2(u)\le H=L^6$.
\end{itemize}
Write $H_>(\cG)$ for the product of all the primes in
the first two entries and $P(\cG)=uH_>(\cG)$.
An omission $D$ is the product of $J$ primes of the first
entry. It is valid if $b=P(\cG)/D=uB$ is admissible and
$e_0$ is precisely the product of the primes of $B$ other
than its $K$ smallest. Thus for given $D,b$ there is at most
one list with this valid omission. We will use
\begin{equation}\label{eq:listwt}
    C_*^2\sum_{\cG}\frac1{P(\cG)}
    \le \frac{C_*^2\cV^{J+K}}{(J+K)!}
       \sum_{e_0\le2Y}\frac1{e_0}\sum_{u\le T}\frac1u
          \ll\log(2Y)\log(2T).
\end{equation}
Fix a power of two $d_0$. Two lists $\cG,\cG'$ are joined
if $D=(H_>(\cG),H_>(\cG'))\in[d_0,2d_0)$ is a valid omission
for both. The labels are $b=uB=P(\cG)/D$,
$a=lA=P(\cG')/D$, so $(A,B)=1$.

\subsect{Positions}
For real $\varrho$ take $\mathfrak t(z)=z_1-\varrho z_2$.
Let $\cZ$ be any finite set of primitive integral vectors
containing $e_1=(1,0)^{\mathsf T}$ with
\[
  1/16\le \mathfrak t(z)/\mathfrak t(z')\le16
                             \qquad (z,z'\in\cZ).
\]
Choose $w_z\in\Z^2$ with $\det(z,w_z)=1$ and put
$r_z=\mathfrak t(w_z)/\mathfrak t(z)$, well defined
modulo one. We use the chosen representative when writing
\begin{equation}\label{eq:rotation}
 z=j_0w_{z'}+h_0z',\qquad j_0=\det(z',z),\qquad
       h_0+j_0r_{z'}=\mathfrak t(z)/\mathfrak t(z').
\end{equation}
In particular $z',j_0$ leave at most $16$ positions $z$.

For the small primes fix a matrix $g_{\rm lo}$ in
$\operatorname{SL}_2$ modulo the least common multiple of
all products $lu$ allowed by the last entry of two lists.
Write
\[
 E_\nu=\operatorname{diag}(1,-\nu),\qquad
              \cP(z)=g_{\rm lo}E_\nu z .
\]
A state $\sigma=(z,\cG)$ requires $u\mid\cP_1(z)$.
For a pair of states $\sigma,\sigma'=(z',\cG')$ with
joined lists compute $\cL$ from Section~\ref{sec:reduction}
with
\begin{equation}\label{eq:readlow}
 \begin{split}
   m&\equiv(\cP_1(z)/u)(DB)^{-1}\pmod i,\qquad
       k\equiv\cP_2(z')\pmod i,\\
   m'&\equiv(\cP_1(z')/l)(DA)^{-1}\pmod j,\qquad
       k'\equiv\cP_2(z)\pmod j .
 \end{split}
\end{equation}
All inverses exist at these primes, and $ui,lj\mid ul$.
Here and below $\cL=0$ if $i$ or $j$ exceeds $G$.

\subsect{The two tests}
Call a state good if it passes the following tests,
which only involve its list and $r_z$.
First require
\begin{equation}\label{eq:first}
      \|t D r_z\|>Y^{-7/10}
       \quad(1\le t\le Y^{1/5},\ d_0\le D<2d_0)
\end{equation}
for integer $t$ and all omissions in that range.
Next use the levels $w=2^i\log f$, $i\ge0$, $w\le\log F$.
At level $w$ call a positive integer $n\le4Y$ exceptional
if for some two omissions and positive integers $v,v'\le e^{w/8}$
\begin{equation}\label{eq:second}
     Dv\ne D'v',\qquad \|(Dv-D'v')n r_z\|\le100 e^{-w}.
\end{equation}
Require $\sum_{n\ {\rm exceptional}}1/n\le e^{-w/4}$
at each level. The two omissions in \eqref{eq:second}
may coincide.

For any list the excluded measure in $r_z$ on the circle is
\begin{equation}\label{eq:excluded}
  \ll W Y^{-1/2}
       +\sum_w W^2 e^{-w/2}\log(4Y)\ll f^{-1/3}.
\end{equation}
Indeed a nonzero integer multiple preserves uniform measure.
The expected harmonic sum at $w$ is
$\ll W^2 e^{w/4-w}\log(4Y)$ and we apply Markov.
For the last inequality use $\log W=O(B_0\ell)$ and
\eqref{eq:margin2}. There are $x^{o(1)}$ endpoints in
these tests, since $D\le F^J$ and all the integers
used have size $x^{o(1)}$.
\subsect{The matrix and the boxes}
On good states with joined lists and $D\mid\det(z,z')$
put
\begin{equation}\label{eq:graph}
  \mx(\sigma,\sigma')=\frac{d_0}{D W}\xi(a)\overline{\xi(b)}
                \cL\,\cK\left(\frac{\det(z,z')}{D},b-a\right),
\end{equation}
and set other entries equal to zero.
Use the same support for the two terms of $\cK$ in
\eqref{eq:kernel}. We call them the equality and the integral.

We record the box construction of \cite[(6.1)]{Hughes}.
For fixed $D$ partition by intervals of length $d_0Y$
for $z_2/\mathfrak t(z)$ and by the lines $[z]_p$ spanned by
$z\bmod p$ at $p\mid D$. Lines must coincide across an edge.
Only boundedly many intervals interact since
\[
  \frac{z'_2}{\mathfrak t(z')}-\frac{z_2}{\mathfrak t(z)}
       =\frac{\det(z,z')}{\mathfrak t(z)\mathfrak t(z')}.
\]
In each interacting pair with fixed lines choose a position
$z_*$ passing \eqref{eq:first} for $D$. Then
$z=h_0z_*+nDw_{z_*}$ with $|n|\ll Y$,
$|h_0+nDr_{z_*}|\ll1$ throughout both boxes.
The lattice $(n/Y,h_0+nDr_{z_*})$ has covolume $Y^{-1}$
and shortest length $\lambda\gg Y^{-4/5}$ by \eqref{eq:first}.
Minkowski gives $\lambda\ll Y^{-1/2}$.
A reduced basis therefore gives integer coordinates
in a box of sides $\asymp\lambda^{-1},Y\lambda$.
In particular
\begin{equation}\label{eq:box}
   z=B_D y,\quad z'=B_D y',\quad
   \det B_D=D,\quad \frac{\det(z,z')}{D}=\det(y,y')
\end{equation}
with $y,y'$ in a box as in Lemma~\ref{lem:freq}.
The matrix $B_D$ may depend on the block. The form
$\cP_1(B_D y)$ has coefficients with gcd with $u$ dividing
$\nu$ because the matrix has determinant $-\nu D$ and
$(D,u)=1$. The same holds for $l$ on the other side.

%% file: sectors.tex
\section{Projection at the large primes}\label{sec:sectors}
Choose lines $\omega_p\in\mathbb P^1(\F_p)$ independently
and uniformly for $p\in\cP_>$. Write $\Pi_\omega$ for the
diagonal projection retaining a state $(z,\cG)$ if
$\omega_p=[z]_p$ at each $p\mid H_>(\cG)$. Put
$\mx_\omega=\Pi_\omega\mx\Pi_\omega$.

\begin{prop}\label{prop:model}
For fixed $D_0$ and any $E_*>0$ choose $A_0$ sufficiently
large. Uniformly in the positions, $\varrho$, $d_0$ and
$g_{\rm lo}$, we have
\begin{equation}\label{eq:graphmom}
     C_*^2\E_\omega
       \sum_{\sigma=(e_1,\cG)}
        [(\mx_\omega\mx_\omega^*)^R]_{\sigma,\sigma}
                                  \ll L^{-2R E_*}.
\end{equation}
\end{prop}

We describe the decomposition of \cite[Section 5]{Hughes}
in this setting. On the probability space of a line at $p$,
write $v_{p,\lambda}=\sqrt{p+1}\,\ind_{\{\lambda\}}$
for the orthonormal line basis of the space $\cH_p$.
The unit constant $\mathbf1_p$ has inner product
$(p+1)^{-1/2}$ with each such vector.
At $\sigma$ the range of $\Pi_\omega$ on functions of
$\omega$ identifies isometrically with
\[
           \bigotimes_{p\in\cP_>,\ p\nmid H_>(\cG)}\cH_p
\]
by adjoining the vectors $v_{p,[z]_p}$ at $p\mid H_>(\cG)$.
We refer to the free factors as registers.
In this direct sum over states the operator of multiplication
by $\mx_\omega$ has blocks $\mx(\sigma,\sigma')$ times the
following maps from $\sigma'$ to $\sigma$.
\begin{itemize}
\item at $p\mid B$, evaluate against $v_{p,[z]_p}$,
\item at $p\mid A$, insert $v_{p,[z']_p}$,
\item leave the other free factors unchanged.
\end{itemize}
Indeed the lines at $p\mid D$ agree by the determinant
condition. Call this operator $\mathcal A_1$.
For the diagonal entry in \eqref{eq:graphmom} we start from
the vector of constants at the given state multiplied by
$\prod_{p\mid H_>(\cG)}(p+1)^{-1/2}$. The projection onto the
range used here is automatic, since $R\ge1$.

Split each register orthogonally into constants and
mean-zero functions. A sector is specified by the set
$E$ of primes where the latter space is used, necessarily
disjoint from the primes of $H_>(\cG)$. In the direction
$\sigma'\to\sigma$, let $I$ be the primes of $B$ in the
starting sector $E'$ and $S$ the primes of $A$ put into
the new sector. Thus
\begin{equation}\label{eq:sector}
       E=(E'\setminus I)\cup S .
\end{equation}
We call the primes in $I$ reused in this direction.
Specify the sets by the ranks in the increasing lists of
primes of $B,A$ separately. A rank above the list length
makes that block zero. There are at most $4^{B_0}=L^{O(1)}$
choices of rank sets. In the reverse direction $I,S$
exchange roles.

One step in either direction adds at most $B_0$ primes.
Each diagonal entry in \eqref{eq:graphmom}, after averaging,
is the squared norm of an alternating product of length
$R$ on its starting vector. Thus we may compress to
\begin{equation}\label{eq:bstar}
                      |E|\le B_*=RB_0
\end{equation}
at every step. The total starting squared norm with
the multiplier $C_*^2$ is at most
\[
 C_*^2\sum_{\cG}\prod_{p\mid H_>(\cG)}(p+1)^{-1}
       \ll T\log(2Y)
\]
by the argument of \eqref{eq:listwt}. Its logarithm is
$o(R)$, by \eqref{eq:thresholds} and \eqref{eq:JW}.
It will suffice to bound the compressed operator by
$O(L^{-E_*-1})$.

\subsect{Two norm problems}
For $I=S=\varnothing$ the operator on each sector is
the identity on its mean-zero factors times the restriction
to lists avoiding $E$ of the matrix
\begin{equation}\label{eq:constant}
   \mx(\sigma,\sigma')
     \prod_{p\mid A}(p+1)^{-1/2}
     \prod_{p\mid B}(p+1)^{-1/2}.
\end{equation}
For an estimate of this matrix we will temporarily allow
$(A,B)>1$, keeping the two products separate.

For the other terms enlarge the mean-zero factors to the
full spaces $\cH_p$ in each sector separately. The original
map is a compression of the enlarged one, by inserting the
orthogonal projections back on each side. In the line basis
write $\lambda'$ for the lines at primes in $E'$, and
$\lambda$ for those in $E$. Use \eqref{eq:sector} with
\[
  \lambda'_p=[z]_p\ (p\in I),\qquad
  \lambda_p=[z']_p\ (p\in S),\qquad
  \lambda_p=\lambda'_p\ (p\in E\cap E').
\]
The remaining scalar factor multiplying \eqref{eq:graph} is
\[
   \prod_{\substack{p\mid A\\p\notin S}}(p+1)^{-1/2}
   \prod_{\substack{p\mid B\\p\notin I}}(p+1)^{-1/2}.
\]
This follows from the indicated inner products with the
constants. In Schur's test use the weight
$\prod_{p\mid H_>(\cG)\ {\rm or}\ p\in E}(p+1)^{-1/2}$.
For fixed input, multiplication of the absolute entries
by output weight divided by input weight leaves at most
\begin{equation}\label{eq:schur}
 \frac1W \left|\cK\left(\frac{\det(z,z')}{D},b-a\right)\right|
       \prod_{\substack{p\mid B\\p\notin I}}(p+1)^{-1}.
\end{equation}
At $p\in I$ the prime stays in the union. At a new prime
of $B$ the two square roots multiply. The factors at
primes of $A$ cancel. For a fixed starting state, sector
and lines, the omission, the new label $b$ and position
$z$ determine all the output data or are impossible.
For fixed output the calculation is the same in reverse.

We will bound the two summands of the kernel separately
in \eqref{eq:schur}. We also use this test for the extra
entries in \eqref{eq:constant} with $I=S=\varnothing$.
The cancellation of weights there holds even if a prime
occurs in both products, since it is counted once in each.

%% file: returns.tex
\section{Counting the returns}\label{sec:returns}
Fix the input $\sigma'$, its sector and lines. Importantly,
$P'=P(\cG')=Da$ is fixed even when the omission varies.
Write
\[
           q_1=\prod_{p\in I}p,\qquad B=q_1 n.
\]
We have the weight at most $1/n$ in \eqref{eq:schur}
apart from the kernel and $1/W$. In all the estimates we
keep $(l,u)\le G$, though we may ignore some other
conditions of $\cL$.

\subsect{The integral}
For fixed $D,u$ use \eqref{eq:box}. The congruence
$u\mid\cP_1(z)$ leaves $O_\nu(Y/u)$ positions, by completing
blocks of side $u$ since $T=Y^{o(1)}$. If a line at
$p\in I$ is prescribed, then $p\nmid D$ and it imposes a
nontrivial linear congruence on the box. For $p\le Y^{1/50}$
use blocks of side $up$ to get $O_\nu(Y/(up))$ positions.
For $p>Y^{1/50}$, ignoring the small modulus leaves
$O(Y/p+Y^{9/10})$ positions by solving in one coordinate.
Only boundedly many blocks of \eqref{eq:box} interact with
the given position at fixed $D$.

The integral is $O_\psi(P^3/Y)$, and
$\sum_{n\asymp Y/(u q_1)}1/n\ll1$. Thus after summing
over $u\le T$ the bound for $q_1=1$ is $O_\nu(P^3\log(2T))$.
For given $q_1>1$ it is
\begin{equation}\label{eq:intreturn}
          \ll_\nu P^3\big(\log(2T)/f+T Y^{-1/50}\big).
\end{equation}
The number of possible $q_1$ is at most
$(1+B_*)^{B_0}=\exp(O(B_0\ell))$, since its primes
belong to $E'$. The sum of \eqref{eq:intreturn} over
these choices is $O_{D'}(L^{-D'})$ for every fixed $D'>0$
by \eqref{eq:margin2}. Here and below a fixed power in
an error estimate is independent of the omission product.

\subsect{The equality for small products}
In \eqref{eq:rotation} we have
$j_0=P'-DuB$. The required divisibility at $u$ gives
\[
             h_0\cP_1(z')\equiv-P'\cP_1(w_{z'})\pmod u .
\]
If soluble, $v=(u,\cP_1(z'))$ divides $|\nu|(u,l)$.
Indeed $v\mid P'\cP_1(w_{z'})$, the gcd of the two
values of the form with $u$ divides $\nu$, and
$(P',u)=(l,u)$. Thus $v\le|\nu|G$ and $h_0$ lies
in a single class modulo $u/v$ independent of $D,B$.

At any $p\mid q_1$ we have $j_0\equiv P'\not\equiv0\bmod p$
since $E'$ avoids the starting list. In the basis
$(z',w_{z'})$ the prescribed line with second coordinate
$j_0$ therefore gives at most one class for $h_0$ modulo
$p$. With a representative $h_1$ of the resulting class
modulo $u q_1/v$, \eqref{eq:rotation} gives
\begin{equation}\label{eq:rotate}
   \left\| D v n r_{z'}-
        \frac{P'r_{z'}+h_1}{u q_1/v}\right\|
                           \le\frac{16v}{u q_1}.
\end{equation}
For $q_1\le Y^{1/50}$, at fixed omission use
Erd\H os--Tur\'an up to $Y^{1/10}$ and the geometric sum.
By \eqref{eq:first} the exponential sums on the progression
of phases in \eqref{eq:rotate} are $O(Y^{7/10})$ at all
these frequencies since $vY^{1/10}\le Y^{1/5}$.
The number of possible $n$ in $[Y/(u q_1),2Y/(u q_1)]$
is
\begin{equation}\label{eq:countrot}
   \ll \frac{Yv}{(u q_1)^2}
       +\frac{Y^{9/10}}{u q_1}+Y^{7/10}\log(2Y).
\end{equation}
Each leaves at most $16$ positions. Multiplying by
$u q_1/Y$ and summing over $u\le T$ gives
\begin{equation}\label{eq:smallret}
        \ll_\nu G\log(2T)/q_1+Y^{-1/12}.
\end{equation}
This costs a fixed power of $L$ when $q_1=1$.
For $1<q_1\le Y^{1/50}$ the sum is again smaller than
every fixed negative power of $L$.
These estimates hold before averaging over the at most
$W$ omissions with weight $1/W$.

\subsect{The equality for large products}
Now let $q_1>Y^{1/50}$. Its largest prime $p_*$ satisfies
$p_*>Y^{1/(50B_0)}$. Choose its level $e^w<p_*\le e^{2w}$.
Write $q_1=H_1 Z_1$, with $H_1$ the product of the
$\min(|I|,b_0)$ largest primes of $q_1$.
By \eqref{eq:near} each prime in $Z_1$ is
$<p_*^{1/(100 B_0)}$, so $Z_1\le e^{w/50}$.
Also $u Z_1\le e^{w/8}$ by \eqref{eq:margin2}.

Fix $H_1,n$ before choosing $D,u,Z_1$.
The lines for the primes of $H_1$ alone give a class
$h_0\equiv h_*\bmod H_1$ independent of these three choices.
This time \eqref{eq:rotation} implies
\[
    \left\| D (u Z_1)n r_{z'}-
                \frac{P'r_{z'}+h_*}{H_1}\right\|
                       \le 16/H_1\le16e^{-w}.
\]
Unless $n$ is exceptional at this level, subtraction and
\eqref{eq:second} show that $DuZ_1$ is unique.
Its factors separate uniquely. Those in $D$ belong to the
starting list above $f$, those in $Z_1$ belong to $E'$,
and those in $u$ are at most $f$. Hence the omission and
label are determined, with $O(1)$ choices for the position.
There are at most $(1+B_*)^{b_0}$ choices of $H_1$.
For exceptional $n$ allow all omissions, $u$ and $q_1$,
using their harmonic sum bound for $n$. Altogether we obtain
\begin{equation}\label{eq:return}
   \ll \frac{\log(4Y)(1+B_*)^{b_0}}{W}
      +T\exp\left(O(B_0\ell)-\frac{\log Y}{400B_0}\right).
\end{equation}
The first term wins every fixed power of $L$ by
\eqref{eq:margin}, since $\log(1+B_*)\le(1+o(1))\ell$
and $b_0\to\infty$. The second does so by \eqref{eq:margin2}.

Schur's test now deals with all the terms with
$S\ne\varnothing$ or $I\ne\varnothing$. One direction has
a reused prime, and the other costs at most a fixed power
of $L$. This suffices even after summing all the choices
of ranks.
\subsect{Removing the disjointness condition}
In \eqref{eq:constant} sum over matched valid omissions
$D$ in the given dyadic interval, allowing $(A,B)>1$.
This operation is on the matrix after projection.
The new entries need no interpretation in terms of
random lines. There was exactly one matched omission
for each joined pair.

Here $q_1=1$. At fixed $D$ consider a prime $p\mid A$
required also to divide $B$. In the integral,
$\sum_{B\asymp Y/u,\,p\mid B}1/B\ll1/p$, and the bound
$O_\nu(Y/u)$ on positions applies. This costs
$O_\nu(P^3\log(2T)/p)$. In the equality for $p>Y^{1/50}$
use the at most $16$ positions for each $B$ and pay $O(T/p)$.
For $p\le Y^{1/50}$ use \eqref{eq:rotate} with $q_1=1$
and $n=B$ restricted to multiples of $p$. As
$p vY^{1/10}\le Y^{1/5}$, the same count gives
\[
        \ll \frac{Yv}{pu^2}+\frac{Y^{9/10}}{pu}
                             +Y^{7/10}\log(2Y).
\]
With the weight $u/Y$ and summation over $u$, this costs
$O_\nu(G\log(2T)/p+Y^{-1/12})$.
Sum over the at most $B_0$ choices of $p$, average over
omissions and use the symmetric estimates in Schur's test.
Thus the enlargement costs $O_{D'}(L^{-D'})$ in norm
for any fixed $D'>0$.

\subsect{Application of the frequency bound}
Use the isometry from states to pairs (state, omission)
given by repeating each coordinate $W$ times with factor
$W^{-1/2}$, including invalid omissions with zero kernel.
The enlarged matrix is the compression by this isometry
of the matrix matching equal omissions, with $1/W$ removed.
We may therefore fix $D$. On each side the label and
position specify the state. Restriction to lists avoiding
the sector, validity, goodness and the weights $\xi$ are
all diagonal operations. In particular we need no
factorization of $\xi$.

For \eqref{eq:readlow} fix $i,j\le G$ and the two classes
of $k\bmod i$ and $k'\bmod j$. Each divisibility test
then acts on just one side. Requiring these exact values
of $i,j$ is a multiplier $c_{ul}$ allowed in
Lemma~\ref{lem:freq}. The factor
$\sqrt{Y/l}\prod_{p\mid A}(p+1)^{-1/2}$ is bounded by
one on the support, as is the corresponding factor for $B$.
In the coordinates \eqref{eq:box} what remains is
\eqref{eq:lowmatrix}, with $m=A,n=B$ in that lemma.
Combining interacting blocks costs a constant by bounded
overlap. The norm in \eqref{eq:constant} is thus
\[
 \ll_\nu G^4\big(H\sqrt G\log(2T)P^{-1/3}+Y^{-1/1000}\big)
                                +O_{D'}(L^{-D'}).
\]
Choosing $A_0$ sufficiently large proves
Proposition~\ref{prop:model}.

%% file: roots.tex
\section{Primitive roots with congruences}\label{sec:roots}
We need the distribution of completed matrices with a
modulus that may contain prime powers. By a root we mean
the starting position of a walk. For coprime positive
integers $u_1,v_1$ let
\[
  g(u_1,v_1)=\begin{pmatrix}u_1&c\\v_1&d\end{pmatrix}
                   \in\operatorname{SL}_2(\Z),
                    \qquad 0\le c<u_1 .
\]
This section concerns only the distribution of
$(u_1,v_1,c/u_1)$, independently of our lists.

\begin{lem}\label{lem:root}
Let $A,B\ge2$ and let $S\ge1$ be any integer.
For $I_1,I_2\subseteq[1,16]$, $I_3\subseteq[0,1)$
intervals and $g_0\in\operatorname{SL}_2(\Z/S\Z)$,
the number of such pairs with $u_1/A\in I_1$,
$v_1/B\in I_2$, $c/u_1\in I_3$ and
$g(u_1,v_1)\equiv g_0\bmod S$ is
\[
   \frac{AB |I_1||I_2||I_3|}{\zeta(2)|\operatorname{SL}_2(\Z/S\Z)|}
                  +O(AB S^2 \min(A,B)^{-1/100}).
\]
\end{lem}

\begin{proof}
This is the counting argument of \cite[Lemma 3.3]{PD},
\cite[Lemma A.1]{LWW} and \cite[Lemma 35]{Hughes}.
We give details for the change in modulus.
Write $u,v$ for $u_1,v_1$ in the proof.
Assume $A\le B$ and lift $g_0$ to entries
$u_0,c_0,v_0,d_1$. Fix $u\equiv u_0\bmod S$.
The conditions on the other entries are equivalent to
\[
  c\equiv c_0,\quad v\equiv v_0\pmod S,\qquad
                  cv\equiv ud_1-1\pmod{u S}.
\]
The last congruence implies $(c,u)=1$.
Let $\cR_u$ be these pairs modulo $u S$. Put
$S_1=(S,u^\infty)$ and $S_2=S/S_1$, using the full
exponents in $S$. We have $(u S_1,S_2)=1$.
Modulo $u S_1$ the right side is a unit. For a unit
$c\equiv c_0\bmod S_1$ the congruence determines $v$
and enforces $v\equiv v_0\bmod S_1$, since $c_0$ is
a unit there. Modulo $S_2$ both entries are fixed.
Thus
\[
           |\cR_u|=u\prod_{p\mid u,\ p\nmid S}(1-1/p).
\]

Put $K_m(h,k)=\sum_{y\bmod m}^*e((hy+k\bar y)/m)$
where $\bar y$ denotes the inverse. The elementary estimate
of \cite[(9.1)]{Hughes} is
$|K_m(h,k)|\ll_\eps m^{3/4+\eps}(h,k,m)^{1/4}$.
With $\gamma S_2\equiv1\bmod uS_1$, orthogonality for
$c\bmod S_1$ gives
\[
 \left|\sum_{(c,v)\in\cR_u}e\left(\frac{hc+kv}{uS}\right)\right|
 \le \frac1{S_1}\sum_{j\bmod S_1}
       |K_{u S_1}(\gamma h+ju,\gamma k(ud_1-1))|.
\]
For $0<\max(|h|,|k|)\le u^{0.02}$ the common gcd with
$uS_1$ is at most $S_1 u^{0.02}$, by reduction modulo
$u$. The right side is $O(u^{0.76}S^2)$.
Smoothing the endpoints of two circle intervals
$J_1,J_2$ from above and below at scale $u^{-0.01}/100$
now gives
\[
  \sum_{(c,v)\in\cR_u}
        \ind_{J_1}(c/(uS))\ind_{J_2}(v/(uS))
    =|\cR_u||J_1||J_2|+O(u^{0.99}S^2).
\]
Indeed expand and shrink each interval before convolution
with a smooth probability density of this scale and compact
support in the smoothing interval. The change in the
constant term costs $O(u^{0.99})$, the retained nonconstant
terms cost $O(u^{0.80}S^2)$, and the Fourier tails are
smaller by repeated integration by parts.

Use the interval $I_3/S$ for $c/(uS)$ and split $B I_2$
at multiples of $uS$. This gives, at fixed $u$,
\[
  \frac{B |I_2||I_3|}{S^2}
         \prod_{p\mid u,\ p\nmid S}(1-1/p)
       +O((B/u+1)u^{0.99} S^2).
\]
The sum of the product on $u\in AI_1$, $u\equiv u_0\bmod S$
is
\[
  \frac{A |I_1|}{S\zeta(2)}\prod_{p\mid S}(1-p^{-2})^{-1}
                  +O(\log(2A))
\]
by expansion over divisors prime to $S$.
Since the group has order $S^3\prod_{p\mid S}(1-p^{-2})$,
by counting primitive first columns and their completions,
this proves the estimate for $A\le B$.

For $B<A$ exchange $u,v$. The second column becomes
$(v-d,u-c)^{\mathsf T}$ since $0<d\le v$.
The change is bijective also on residue matrices and
$(v-d)/v=1-c/u-1/(uv)$. Enlarging or shrinking the reflected
interval by $1/(AB)$, with intersection with $[0,1)$,
affects the main term by $O(1)$.
\end{proof}

%% file: trace.tex
\section{Transfer of the moment to integer positions}\label{sec:trace}
Let $D_M=d_0YM$. Work in
\[
           \cW=[D_M,16D_M]\times[N,2N].
\]
An integer state $(P_0,\cG)$ consists of a primitive integral
position $P_0$ in this rectangle and a list with
$P(\cG)\mid (P_0)_1$. Its test parameter is
$r_{P_0}=-\nu c/u_1$ for $P_0=(u_1,v_1)^{\mathsf T}$ with
the completion of Section~\ref{sec:roots}. Good states are
defined by the same two tests at this parameter.

For a pair of integer states with joined lists write
$P_0=(Dbm,k')^{\mathsf T}$, $P_1=(Dam',k)^{\mathsf T}$.
Let $\mathsf K$ have entries
\begin{equation}\label{eq:intedge}
    \frac{d_0}{D W}\xi(a)\overline{\xi(b)}\cL
          \big(\ind_{t=\nu(a-b)}-H_\nu(t;a,b)\big),
               \qquad t=\det(P_0,P_1)/D
\end{equation}
on these pairs and zero otherwise. Let $\mathsf A$ be its
restriction to good states on both sides, extended by zero.
Neither matrix imposes any conditions on $m,k,m',k'$ other
than those given by the states and this formula.

\begin{lem}\label{lem:trace}
With $E_*,A_0$ as in Proposition~\ref{prop:model},
\begin{align}
  C_*^2 \operatorname{tr}((\mathsf A\mathsf A^*)^R)
       &\ll D_M N L^{-2R E_*},                                  \label{eq:trace}\\
  C_*^2 \sum_{\sigma,\sigma'}
       |(\mathsf K-\mathsf A)(\sigma,\sigma')|
       &\ll D_M N \big(L^{O(1)}P^3 f^{-1/3}+x^{-1/4000}\big).
                                                                  \label{eq:failed}
\end{align}
\end{lem}

\begin{proof}
We first recall the change of coordinates of
\cite[Lemma 31]{Hughes}. Fix the root $P_0=(u_1,v_1)^{\mathsf T}$
and write $g=g(u_1,v_1)$, $r=c/u_1$.
Every primitive $P_1$ with $\nu\mid\det(P_0,P_1)$ is
uniquely $g E_\nu z$ with $z$ primitive and $(z_1,\nu)=1$,
by looking at the second coordinate of $g^{-1}P_1$.
The same is true of any primitive position with determinant
divisible by $\nu$ against such a $P_1$, since $z_1$ is a
unit modulo $|\nu|$. Each term in \eqref{eq:intedge} forces
this divisibility if nonzero. For the integral this follows
from the invariance of $\fM_\nu$ under translation by $1/\nu$.
On such positions
\[
     \det(g E_\nu z,g E_\nu z')=-\nu\det(z,z').
\]
The two terms in parentheses in \eqref{eq:intedge} therefore
give $\cK(\det(z,z')/D,b-a)$, by the measure-preserving map
$\alpha\mapsto-\nu\alpha$ on the circle. Here $D$ is
coprime to $\nu$ and divides $\det(z,z')$.
Moreover $\mathfrak t(z)=z_1-\nu r z_2$ gives
\begin{equation}\label{eq:realpos}
        g E_\nu z=(u_1\mathfrak t(z),\
                          v_1\mathfrak t(z)-\nu z_2/u_1)^{\mathsf T}.
\end{equation}
Its test parameter is exactly $r_z$ modulo one.
Indeed $g E_\nu w_z$ has determinant $-\nu$ against
$g E_\nu z$, so it is $-\nu$ times the second column of
the completion plus an integral multiple of $g E_\nu z$.
Take first coordinates and divide.

For $p>f$ the condition $p\mid(g E_\nu z)_1$ fixes the
kernel line of the first row of $g E_\nu\bmod p$ to be
$[z]_p$. A uniform matrix $g$ of determinant one modulo
$p$ gives a uniform line. Its first row is uniform among
nonzero rows and $p\nmid\nu$. At the small primes the
tests on positions and edges are precisely
$u\mid\cP_1(z)$ and \eqref{eq:readlow} with the reduction
of $g$ in place of $g_{\rm lo}$.

\subsect{Real parameters and paths}
Allow real $u_1=D_M y$, $v_1=N y'$, $0\le r<1$
with $(y,y')\in[1,16]\times[1,2]$, and take the positions
$z$ as above for which \eqref{eq:realpos} belongs to
$\cW$, with $|z|\le C_\nu R d_0Y$. Here the constant may
also depend on $\psi$. This is a set $\cZ$ of the required
kind with $\varrho=\nu r$. The size cutoff does not bind on
a path starting at $e_1$ of length at most $2R$. Indeed
$z_2/\mathfrak t(z)$ changes by $O(d_0Y)$ per edge, as
in \eqref{eq:box}, and $\mathfrak t(z)\in[1/16,16]$.

A path is specified by its positions $z$ and lists.
There are $x^{o(1)}$ possibilities over all the relevant
parameters, since the logarithm of their number is
\[
        O_\nu(R((J+B_0)L^\vt+\log T+\log R))=o(L).
\]
Here one can encode the first entry of a list by its
product and the remaining two by integers at most $2Y$.
The same $o(L)$ bound holds for the logarithm of the
modulus consisting of
\begin{itemize}
 \item every distinct prime above $f$ in the lists once,
 \item the least common multiple of the products $lu$ on
       the edges of this path.
\end{itemize}
The two moduli are coprime. In particular we use only a
modulus for a single path in counting integer roots.
A uniform $g_{\rm lo}$ reduces uniformly to the low part
of this modulus. Indeed reduction of the special linear
group is onto for divisors, by the Chinese remainder theorem
and lifting at each prime power. Lift a primitive first
column and correct the determinant in the other column
using a unit entry of the first.

Fix the path and the residue matrix for this modulus.
The edge weights including the congruence restrictions
are then fixed, with complex conjugation and reversal
at adjoint steps. It remains to count roots with the
position and goodness restrictions in $(y,y',r)$.
Their indicators have the boundary estimate of
\cite[Lemma 32]{Hughes}, which we detail here.
In \eqref{eq:realpos} the boundaries after rescaling are
\[
  y\mathfrak t(z)\in\{1,16\},\qquad
  y'\mathfrak t(z)-\nu z_2/(D_M N y)\in\{1,2\}.
\]
On the relevant range the derivatives in $y,y'$,
respectively, are at least $1/16$ in absolute value
and the other derivatives are $x^{o(1)}$. Include the
endpoints for $\mathfrak t(z)$ as well. Choose
$w_z$ of size $O(1+|z|)$ by B\'ezout. The test parameters
are monotone before taking residues, with derivative
$-\nu/\mathfrak t(z)^2$ in $r$. The bounds following
\eqref{eq:excluded} therefore give $x^{o(1)}$ boundary
values of $r$, also for a failed test.
Divide the parameter box into cubes of side $x^{-1/3600}$
with shortened end cubes. The cubes meeting a boundary
have total volume $x^{-1/3600+o(1)}$ by the derivative
bounds. Apply Lemma~\ref{lem:root} to every cube,
using it also for upper bounds on these last cubes.
Since $\min(D_M,N)\ge x^{1/6}$ the summed error, divided
by $D_MN$, is
\[
             \ll x^{-1/600+3/3600+o(1)}+x^{-1/3600+o(1)}.
\]
We may sum this over paths and residue matrices. The
absolute weights, even with $C_*^2$, are $x^{o(1)}$ by
\eqref{eq:JW}, \eqref{eq:margin2} and $R\ell=o(L)$.

\subsect{Two applications of the count}
Use closed paths of length $2R$ with the starting and
ending position $e_1$ and the same initial and final list.
By the preceding count the left side of \eqref{eq:trace}
equals $D_M N/\zeta(2)$ times the integral over
$(y,y',r)$ of the left side of \eqref{eq:graphmom}, averaged
also over $g_{\rm lo}$, up to $O(D_MN x^{-1/4000})$.
Indeed a uniform residue matrix gives independent lines
at the large primes and an independent uniform matrix at
the small ones. Inconsistent prescriptions of the same
line on a path have weight zero in both counts.
Proposition~\ref{prop:model} and $R\ell=o(L)$ give
\eqref{eq:trace}.

For \eqref{eq:failed} use paths of length one rooted at
the failing state, treating both terms in absolute value
and reversing the edge if necessary. At the small primes,
for fixed primitive $z,z'$,
\begin{equation}\label{eq:smallprob}
 \Prob_{g_{\rm lo}}\big(u\mid\cP_1(z),\ l\mid\cP_1(z')\big)
           \ll_\nu \frac1{\lcm(u,l)}\le \frac{G}{ul}
\end{equation}
on the support of $\cL$. In fact at $p$ keep the condition
with larger exponent $j_1$. A uniform primitive row
evaluated on $E_\nu z$ has probability at most
$(1-p^{-2})^{-1} p^{v_p(\nu)-j_1}$ to vanish modulo
$p^{j_1}$, and likewise for $z'$. Multiply over $p$.

At the large primes the cost is at most
$1/(H_>(\cG) A)$ for a root with list $\cG$ and other
label $a=lA$. For given omission and labels the sum
over positions on the other side is $O_\psi(1+P^3)$
by \eqref{eq:rotation}, since $\det(e_1,z')/D$ takes
one value for the equality and $O(Y)$ values for the
integral. The integral of the indicator of failure at
the root costs $O(f^{-1/3})$ by \eqref{eq:excluded},
since $-\nu r$ is uniform modulo one. Average the
omissions with weight $1/W$, use
$\sum_{a\sim Y}1/(l A)\ll1$ and \eqref{eq:listwt}
for the root. This proves \eqref{eq:failed}. In particular
the cost at the small primes is logarithmic even when
$T$ exceeds $f$.
\end{proof}

%% file: passage.tex
\section{Returning to the square}\label{sec:passage}
We finish the proof of Proposition~\ref{prop:det}.
Use the inner product conjugate-linear in its first entry
with weight $C_*^2$ on the integer states of
Section~\ref{sec:trace}. For a state $\sigma=(P_0,\cG)$ put
\[
  F_0(\sigma)=
      \overline{\alpha_{(P_0)_1/P(\cG)}}\,\beta_{(P_0)_2}.
\]
It is bounded by $L^{2C_3}$, and
\begin{equation}\label{eq:endnorm}
   \|F_0\|_*^2\ll D_M N L^{4C_3+2}
\end{equation}
by counting multiples of $P(\cG)$ in the first coordinate
and using \eqref{eq:listwt}.

We include the localization of \cite[(8.10)--(8.11)]{Hughes}
to make explicit the dependence on the number of lists.
Partition positions by intervals of length $1/(d_0 Y M^2)$
in the slope $(P_0)_2/(P_0)_1$. An edge has determinant
$O_\nu(d_0Y)$ and hence changes the interval by a bounded
amount. Each interval contains $O(d_0Y)$ primitive positions.
Indeed the determinant against any one of them takes
$O(d_0Y)$ values, with $O(1)$ possibilities for the
other position for each value by the first coordinate
restriction. Each first coordinate has $O(L)$ prime factors.
Therefore the maximum number $N_*$ of states over one
interval satisfies
\[
    N_*\ll d_0YT L^{O(J+B_0)},\qquad \log N_*=o(R),
\]
using $\log d_0\le J\log F$ for nonempty blocks.

Write $F_j$ for the restriction of $F_0$ to interval $j$
and $V_j$ for its restriction to all intervals which can
interact with $j$. For $\mathsf B=\mathsf A\mathsf A^*$
write $t_j$ for the sum of the diagonal entries of
$\mathsf B^R$ over the states of $j$. By positivity,
\[
   \langle F_j,\mathsf B^R F_j\rangle_*
       \le C_*^2 N_* L^{4C_3} t_j.
\]
Spectral H\"older and Cauchy give
\[
   |\langle F_j,\mathsf A V_j\rangle_*|
       \le\|V_j\|_*\|F_j\|_*^{1-1/R}
          \langle F_j,\mathsf B^R F_j\rangle_*^{1/(2R)}.
\]
Sum by H\"older with exponents $2,2R/(R-1),2R$.
By \eqref{eq:endnorm}, bounded overlap and \eqref{eq:trace},
and then by \eqref{eq:failed} to restore all states, we get
\begin{equation}\label{eq:pairing}
  |\langle F_0,\mathsf K F_0\rangle_*|
                \ll d_0 Y x L^{4C_3+3-E_*}.
\end{equation}

The endpoint product on \eqref{eq:positions} is
$\alpha_m\beta_k\overline{\alpha_{m'}\beta_{k'}}$.
Both positions are in the rectangle for all terms of
interest. For $0<|t|\ll_\nu Y$ they are primitive.
Indeed any common prime of the coordinates of the first
would exceed $Z$ by the support of $\beta$ and could not
divide $Db$, so it would divide $m,k'$ and hence $t$.
The same reasoning applies to the second. The terms with
$t=0$ will be bounded in absolute value as in
Section~\ref{sec:reduction}, whether included or omitted.

Divide \eqref{eq:pairing} by $d_0$ and sum over its
$O(L)$ dyadic values. For fixed $a,b$ with $(A,B)=1$,
every product $D$ of $J$ distinct primes of $\cP_>$
avoiding $AB$ supplies exactly one pair of joined lists.
Conversely these are all pairs. Their weight, including
the factors from the inner product and the kernel, is
\begin{equation}\label{eq:draw}
   \frac{C_*^2}{W}\sum_D\frac1D
     =\frac{C_*^2\cV^J}{W J!}
             \left(1+O\left(\frac{(J+B_0)^2}{f}\right)\right)
     =\frac{K!}{\cV^K}
             \left(1+O\left(\frac{(J+B_0)^2}{f}\right)\right).
\end{equation}
Indeed, in independent draws of probability $1/(p\cV)$
the union bound gives the displayed loss for repeats
or hits on $AB$. The factor $J!$ removes the order.
This calculation applies also to the absolute bound for
the $t=0$ terms. By the pair bounds of
Section~\ref{sec:reduction} the error in the draw is
negligible to any logarithmic precision even with $P^3$.
Now use \eqref{eq:margin}, choosing $D_0$ first for the
discarded pairs, $E_*>A_*+4C_3+10$ and then $A_0$ as
in Proposition~\ref{prop:model}. This proves \eqref{eq:det}.

%% file: arcs.tex
\section{The integrals around rationals}\label{sec:arcs}
It remains to show that $\cQ_{\rm maj}\ll x Y L^{-A_*}$
for the coefficients of Proposition~\ref{prop:typeII}.
This will finish its proof by taking $A_*>2D_*+2$ in
\eqref{eq:det} and using \eqref{eq:square}.
The major integral in \cite[Section 8]{Hughes} uses
factorization of the weights on the labels. Here we can
fix all but one large prime of a label, after dealing with
the common small primes.

\subsect{The small moduli}
Fix $i,j\le G$ with $\rad(i)=\rad(j)$, and write
$l=il'$, $u=ju'$. We require $(l'u',ij)=1$.
To enforce that $i,j$ are the exact common parts there
remains only the condition $(l',u')=1$.
In this major term expand it as
$\sum_{v\mid l',\,v\mid u'}\mu(v)$ and truncate at
$v\le L^{D_2}$. The error is
\[
             \ll_\nu x Y L^{4C_3+3}P^3 G^2 L^{-D_2}
\]
by the pair estimate of Section~\ref{sec:reduction}, since
$O(Y^2/v^2)$ pairs are possible for fixed $i,j,v$.
Choose $D_2$ sufficiently large. This truncation has no
effect on the earlier treatment of the equality.

The arcs of $\fM_\nu$ are disjoint for large $s,Q$ and
there are $O_\nu(P^2)$ of them. On each write the frequency
as $h/q+\lambda/Y$, with $q\le|\nu|P$, $|\lambda|\ll_\nu P$.
Fix the classes of $a,b,m,m',k,k'$ modulo $qij$. This fixes
both congruences in $\cL$ and the rational part of the
phase. All remaining restrictions are on the individual
variables, and the number of choices so far is bounded
by a fixed power of $L$.

\subsect{The real variables}
Put $X=MN\asymp x$ and write $w_1=bmk/(YX)$,
$w_2=am'k'/(YX)$. The remaining factor is
\[
     \Phi_\lambda(X(w_1-w_2))\,e(\nu\lambda(b-a)/Y),
       \qquad \Phi_\lambda(v)=\psi(-v/\nu)e(\lambda v).
\]
Here $1\le w_i\le 8$. In coordinates $z=\log w_2$,
$\zeta=X\log(w_1/w_2)$ apply Fourier inversion to
\[
  \phi(e^z)\phi(e^{z+\zeta/X})
          \Phi_\lambda(Xe^z(e^{\zeta/X}-1)),
\]
with $\phi$ smooth, compactly supported in $(0,\infty)$
and equal to one on $[1,8]$. The support in both variables
is bounded uniformly. Derivatives of order $j$ cost
$O_{j,\nu}(P^j)$, so, using angular frequencies, we have
\begin{gather}
  \Phi_\lambda(X(w_1-w_2))=
       \frac1X\int_{\R^2}F_\lambda(t/X,v_1)
                w_1^{it} w_2^{i(v_1-t)}\dd t\dd v_1,
                                                               \label{eq:mellin}\\
  |F_\lambda(t/X,v_1)|
    \ll_{j,\nu}(1+|t|/(XP))^{-j}(1+|v_1|/P)^{-j}.\nonumber
\end{gather}
On the restrictions just fixed let
\[
 \cB(t)=Y^{-1}\sum_b\overline{\xi(b)}e(\nu\lambda b/Y)b^{it},
 \quad \cM(t)=M^{-1}\sum_m\alpha_m m^{it},
 \quad \cN(t)=N^{-1}\sum_k\beta_k k^{it}.
\]
Put $Q_1=\cB\cM\cN$, and use $Q_2$ for the analogous
product for $a,m',k'$ with the conjugated coefficients
and the other sign of $\lambda$.
Since $(YX)^2/(XY)=XY$ after the two changes of variable,
the contribution is an integral in $\lambda$ of $XY$
times
\[
      \int_{\R^2} F_\lambda(t/X,v_1)
            Q_1(t)Q_2(v_1-t)(YX)^{-iv_1}\dd t\dd v_1
\]
up to a coefficient of modulus at most one.
On every interval $\cI$ of length at least one,
\begin{equation}\label{eq:mv}
   \int_{\cI}|\cM(t)\cN(t)|^2\dd t
                 \ll L^{2C_3+3}(1+|\cI|/X)
\end{equation}
by the mean value theorem for Dirichlet polynomials
as in \cite[(8.14)]{Hughes}, since the coefficients of
the product are $O(L^{C_3}\tau_2(n)/X)$.
The trivial estimate for $\cB$, Cauchy and
\eqref{eq:mellin} thus allow us to discard
$|t|>XPL$ or $|v_1|>PL$ with arbitrary logarithmic
saving, summing dyadic tails in the two variables.
Again by Cauchy it suffices to prove for any fixed $A'>0$
\begin{equation}\label{eq:need}
       \int_{|t|\le2XPL}|\cB(t)\cM(t)\cN(t)|^2\dd t
                                     \ll_{A'} L^{-2A'} .
\end{equation}

\subsect{One prime left free}
We use two estimates from Hughes and give their hypotheses
here. First for every $A''>0$,
\begin{equation}\label{eq:mob}
       \sup_{|t|\le2XPL}|\cM(t)|\ll_{A''} L^{-A''}.
\end{equation}
Fix the part $m_0$ in \eqref{eq:alpha}. For $m=m_0d$
the condition $m$ in the given class modulo $qij$
restricts $d$ to a set of unit classes, since
$qij<Z$ and $R_Z(d)=1$. Expand on the unit group,
at cost at most $qij$. The sum in $d$ has coefficients
$\mu(d)R_Z(d)\chi(d)d^{i(t+\tau)}$ on an interval in
$[M/m_0,2M/m_0]$ above $U$. Apply
\cite[Lemma 30]{Hughes} with base $Q$, so $Z$ is exactly
as there. On a nonempty interval $Q^{1/6}\le M/m_0\le 2Q$
for large $Q$ by $MN\asymp x$, $N\ge x^{1/6}$ and
$d>U$. Also $|t+\tau|\le Q^3$ and the modulus is at most
a fixed power of $L$. This gives an arbitrary logarithmic
saving relative to $M/m_0$. Since
$\sum_{\topr(m_0)\le Z}1/m_0\ll L$ the result follows.
Next distinguish the least prime $p>f$ of $b$ and
fix $r=b/p$. Divide $p$ into dyadic ranges $[D,2D)$.
For fixed $r,D$ the corresponding part of $\cB$ is
$(D/Y) r^{it}\mathcal P_D(t)$ with
\[
           \mathcal P_D(t)=\frac1D\sum_{p\in[D,2D)} v_p p^{it},
                          \qquad |v_p|\le1.
\]
Every condition and the whole weight of $b$ can be put
in $v_p$. Moreover
\[
       \sum_{r\le2Y/f}\,
        \sum_{\substack{D\ {\rm dyadic}\\ Y/2<Dr\le2Y}}
                      \frac{D}{Y}\ll\log(2Y).
\]
Minkowski therefore reduces \eqref{eq:need} to the same
estimate with $\mathcal P_D$ in place of $\cB$, with a
larger value of $A'$.

Fix $A_s>0$. By \cite[Lemma 34]{Hughes} the unit intervals
with integer endpoints meeting
\[
          \{t: |t|\le2XPL,\ |\mathcal P_D(t)|>L^{-A_s}\}
\]
satisfy $\sum_{\cI}\sup_{t\in\cI}|\cN(t)|^2\ll L^{2C_3+1}$.
Indeed use principal characters of modulus one, putting
the restrictions into the coefficients. Take the base $x$,
the length $X\asymp x$, the exponent $A_0+2$ on the time
range and, if necessary, increase the threshold exponent
by one to account for $\log x$ in place of $L$.
We have $N\ge x^{1/6}$, $\log D\le(\log x)^\vt$, and
$2D>f$ exceeds every fixed power of $\log x$ for large $s$.
In particular it meets the lower bound in that lemma
after $A_s$ has been fixed.
The contribution on these intervals is
$\ll L^{2C_3+1-2A''}$ by \eqref{eq:mob} and
$|\mathcal P_D|\ll1$. On their complement \eqref{eq:mv}
gives $\ll L^{2C_3+4+A_0-2A_s}$.
Choosing $A_s,A''$ sufficiently large proves
\eqref{eq:need} and its conjugate counterpart.
This completes the proof of Proposition~\ref{prop:typeII}
and hence of Proposition~\ref{prop:arbitrary}.

%% file: references.tex
\subsect{How the two errors enter}
Return to the example of a prescribed set of even quotients
and $b=1$. The argument just completed makes the contribution
of admissible quotients to the error at $w$ smaller than
any fixed negative power of $\log Q$, provided we take $B$
large enough. It is the removal of the other quotients
that costs $s^{-1+\eps}$ in our proof. The passage from $w$
to $s$ costs $O_r(1/s)$ even on the full set. Thus improving
the latter estimate alone would leave the error in
Theorem~\ref{th:test} unchanged. For example, the method
of Sections~\ref{sec:typical}--\ref{sec:arcs} does not give
the analogous logarithmic saving for weights supported on
quotients of the form $2p$ with $p$ prime. Such quotients
have at most one distinguished prime.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature searches, code
and internal reviews.
The supplement \texttt{Labels.lean} checks finite identities
for the two local laws and the omitted prime, the
Cauchy step in Lemma~\ref{lem:sparseLS} and several
determinant identities. It was checked with Lean 4.35.0
and Mathlib at commit \texttt{56a00585}. The script \texttt{labels\_checks.py}
tests finite instances, including the list multiplicities
and the count modulo prime powers. Neither check establishes
the analytic estimates. The proofs are proposed arguments.
No part is claimed to have been verified and understood by
a human.

\clearpage
\begingroup
\fontsize{11pt}{14pt}\selectfont

\endgroup